\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Sparse relations, heights and an effective Zilber-Pink theorem for unicritical parameters},
  pdfauthor={Sean Litsey},
  pdfsubject={Arithmetic dynamics},
  pdfkeywords={unicritical polynomial, postcritically finite, small points, sparse relation, critical height, unlikely intersections, Zilber-Pink, optimal subvarieties}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\Qtr}{\Q^{\rm tr}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\AG}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\Orb}{\operatorname{Orb}}
\newcommand{\Prep}{\operatorname{Prep}}
\newcommand{\kk}{\kappa_d}
\newcommand{\Kg}{K_G}
\newcommand{\pc}{\mathcal P_d}

\newcommand{\Hd}{\widehat h}
\newcommand{\Gam}{\Gamma}
\newcommand{\eps}{\varepsilon}
\newcommand{\cl}[1]{\langle #1\rangle}
\title[Sparse relations, heights and Zilber--Pink for unicritical parameters]{Sparse relations, heights and an effective\\
Zilber--Pink theorem for unicritical parameters}
\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}
\date{December 19, 2026}

\begin{document}
\begin{abstract}
We study differences of parameters $c$ for which the critical point of $z^d+c$
has small canonical height, and the preperiodic points of fixed polynomials.
For quadratic postcritically finite parameters, the differences of any $k$
parameters are multiplicatively independent modulo torsion outside a finite
computable set, for every $k$. This contrasts with singular moduli, where a
special curve already occurs at six terms. More generally we decide when a
sparse sum of products of powers of differences, with arbitrary exponents, can
vanish, and we bound the height of such a product from below. We also classify
the subvarieties of a product of parameter lines and dynamical lines that carry
a generic sequence of small points. These results give an effective
Zilber--Pink theorem for such products when the dynamical lines are unrelated.
The dynamical lines may carry any nonexceptional polynomials with algebraic coefficients. The sum of the degrees of all optimal subvarieties of a variety is bounded by a
recursive function of its degree, and the optimal subvarieties can be listed.
The qualitative statement is easy in this setting, and the new content is the
computable bound, the allowance for small height and the listing. As
consequences we obtain a computable form of the DeMarco--Mavraki bound for
postcritically finite pairs on plane curves, for every degree $d$ of the
polynomials $z^d+c$, and an effective
form of the unrelated case of a conjecture of Ghioca and Nguyen.
\end{abstract}
\maketitle

\section{Introduction}

Let $d\ge2$ be an integer and put
\[
       f_c(z)=z^d+c,\qquad P_j(c)=f_c^j(0),\qquad
       \kk(c)=\Hd_{f_c}(0)=\lim_{j\to\infty}d^{-j}h(P_j(c))\quad(c\in\Qbar),
\]
where $h$ is the absolute logarithmic Weil height. A parameter $c$ is
postcritically finite, or PCF, if the orbit of zero is finite. The set $\pc$ of
these parameters is the zero set of $\kk$ in $\Qbar$. All PCF parameters are
algebraic integers, since $P_j-P_i$ is monic for $j>i\ge0$. Put $G=\mu_{d-1}$.
For $\xi\in G$ the map $z\mapsto\xi z$ conjugates $f_c$ to $f_{\xi c}$, so
$\pc$ and $\kk$ are invariant under $G$.

PCF parameters play the role that CM points play on the modular curve. Baker and
DeMarco~\cite{BD} proved that for fixed $a,b$ the parameters $c$ for which both
$a$ and $b$ are preperiodic under $f_c$ are infinite in number exactly when
$a^d=b^d$. Fu~\cite[Theorem 1.1]{FuUniformUnicritical} bounds uniformly the number of parameters for which two fixed inequivalent marks are both preperiodic for the same unicritical polynomial. Ghioca, Krieger, Nguyen and Ye~\cite[Theorem 1.1]{GKNY} proved that
an irreducible plane curve contains infinitely many PCF pairs exactly when it is
a line $x=b$ or $y=b$ with $b\in\pc$, or a line $y=\xi x$ with $\xi\in G$.
DeMarco and Mavraki~\cite{DM} extended this to all dimensions for $d=2$. In the
language of unlikely intersections, the special subvarieties of $\AG^n$ are cut
out by equations $x_j=b$ and $x_j=\xi x_i$. This paper studies three questions
about tuples of such parameters. Which sparse relations can hold among their
differences? How small can the height of a product of differences be? How many
optimal subvarieties can a variety of given degree have? The first two questions
lead to a classification of small points. The classification, together with an
effective cutting method, answers the third.

\subsection{Sparse relations}
Given distinct $c_1,\ldots,c_k$, we ask which equations of the form
\begin{equation}\label{eq:sum}
 \sum_{\nu=1}^s a_\nu U_{m_\nu}(c)=0,\qquad
 U_m(c)=\prod_{i<j}(c_i-c_j)^{m_{ij}},\quad
 m\in\Z^{\binom{k}{2}},
\end{equation}
can hold when the $\kk(c_i)$ are small. The equation
$(c_1-c_2)+(c_2-c_3)=c_1-c_3$ holds identically. For $d>2$ there is a second
source of identities. If $\xi\in G$, $\xi\ne1$ and $c\ne0$, the three distinct
entries $0,c,\xi c$ satisfy $(\xi c-0)^{d-1}=(c-0)^{d-1}$. There are such
examples in $\pc$ of unbounded degree.

The simplest consequence concerns quadratic parameters and no coefficients.
For singular moduli, Aslanyan, Eterovi\'c and Fowler~\cite[Theorems 1.4 and 1.5,
Example 1.7]{AEF} study the equation
$\prod_{i=1}^n(x_i-y)^{a_i}=1$ with $a_i\in\Z\setminus\{0\}$. For fixed $n$, all
but finitely many solutions lie on finitely many explicitly determinable
multiplicative special curves. There are no such curves for $n\le5$, and one
occurs for $n=6$. For quadratic PCF parameters nothing of this kind happens, at
any number of terms.

\begin{corollary}\label{cor:quad}
Let $k\ge2$ and let $\Gamma\subset\Qbar^\times$ be a group. Suppose that
$\gamma_1,\ldots,\gamma_t\in\Gamma$ are such that every element of $\Gamma$ has a
positive power in the group they generate. There is a finite set
$E\subset\mathcal P_2$ containing $0$, which one can compute from $k$ and
$\gamma_1,\ldots,\gamma_t$, with the following property. Let
$c_1,\ldots,c_k$ be distinct PCF parameters for $z^2+c$. If a product of
integral powers of differences $c_i-c_j$, each having at least one endpoint
outside $E$, has some positive power in $\Gamma$, then all the exponents vanish.
\end{corollary}

For $\Gamma=\{1\}$ this says that the differences with an endpoint outside $E$
are multiplicatively independent modulo torsion. The corollary follows from the
general criterion below.

Let $K\subset\Qbar$ be any field and write $\Kg=K(G)$. Choose one
representative $t_j$ among the entries of each nonzero $G$-orbit in the tuple.
Write $c(X)$ for the list obtained by replacing every entry $\xi t_j$ by
$\xi X_j$ and keeping zero fixed. The variables $X_j$ are independent, and
$c(t)=c$.

\begin{theorem}\label{thm:sparse}
For $d,k,r\ge2$ one can compute a positive integer $D=D(d,k,r)$ and a positive
rational number $\eps=\eps(d,k,r)$ with the following property. Suppose that the
$c_i\in\Qbar$ are distinct and $\kk(c_i)\le\eps$ for all $i$. Put
\[
 I=\{j:[\Kg(t_j):\Kg]\le D\},\qquad
 x_j=\begin{cases}t_j& j\in I,\\ X_j&j\notin I.\end{cases}
\]
For $1\le s\le r$, $a_\nu\in K$ and arbitrary integer exponent vectors,
\eqref{eq:sum} holds if and only if
\[
      \sum_{\nu=1}^s a_\nu U_{m_\nu}(c(x))=0
        \quad\text{in }\Kg(t_j:j\in I)(X_j:j\notin I).
\]
\end{theorem}

The degrees are measured before adjoining any representatives. Changing a
representative preserves its degree and rescales one variable. For $d=2$ each
nonzero parameter has its own variable. Thus even for PCF parameters of
unrestricted portraits and coefficients of unrestricted height, the only
relations left after this substitution are rational function identities. The
bounds on the number of terms and on the number of parameters cannot be
dropped, as we show in Section~\ref{sec:necessity}.

Theorem~\ref{thm:sparse} is the dynamical analogue of the finiteness theorems for
multiplicative relations among singular moduli of Pila and
Tsimerman~\cite[Theorem 1.2]{PT}, Fowler~\cite[Theorems 1.6 and 1.7]{Fowler} and
Aslanyan, Eterovi\'c and Fowler~\cite{AEF}. For roots of unity a vanishing sum of $r$ terms has, up
to the obvious symmetry, boundedly many nondegenerate solutions in terms of $r$
alone, by Mann~\cite{Mann}, Conway and Jones~\cite{ConwayJones} and
Evertse~\cite{Evertse}. Theorem~\ref{thm:sparse} plays the role of Mann's
theorem. The symmetry that acts on roots of unity is replaced by the finite group
$G$.

\subsection{Relative heights}
For two terms the identity can be read off by collecting proportional linear
factors. Write
\begin{equation}\label{eq:collected}
 U_m(c(X))=\alpha\prod_{e\in\mathcal E}\ell_e(X)^{n_e},
 \qquad \alpha\in\Q(G)^\times,
\end{equation}
where the forms $\ell_e$ are $X_i$ and $X_i-\xi X_j$ with $i<j$ and $\xi\in G$.
Use each form once, allowing $n_e=0$. A difference with zero and a difference
within one orbit both give a unary factor. The forms are pairwise
nonproportional, so the $n_e$ are unique. Write $\supp e$ for the set of one or
two indices in $\ell_e$.

\begin{theorem}\label{thm:height}
For $d,k\ge2$ one can compute a positive integer $\Lambda=\Lambda(d,k)$ and
positive rationals $\beta=\beta(d,k)$ and $\eps_0=\eps_0(d,k)$ as follows. Suppose that
$\kk(c_i)\le\eps_0$ for the distinct entries $c_i$. Let $y\in\Qbar^\times$ and
$a,q\ge1$ be integers such that $[\Kg(y^a):\Kg]\le q$. Then
\begin{equation}\label{eq:relative}
 h(U_m(c)/y)\ \ge\
 \beta\sum_{\substack{e\in\mathcal E\\
       \max_{j\in\supp e}[\Kg(t_j):\Kg]>q\Lambda}}|n_e| .
\end{equation}
\end{theorem}

In degree two this counts $|m_{ij}|$ whenever at least one endpoint has degree
greater than $q\Lambda$ over $K$. The other exponents may be arbitrarily large.
Linear dependence on $q$ is necessary. Indeed take $c_1=y$ a nonzero PCF
parameter, $c_2=0$, $m_{12}=a=1$, $K=\Q$ and $q=[\Q(G,y):\Q(G)]$. The height is
zero and $q$ can be arbitrarily large.

Habegger~\cite{Habegger} proved that only finitely many singular moduli are
algebraic units, and Bilu, Habegger and K\"uhne~\cite{BHK} made this effective
and showed that no singular modulus is a unit. Both proofs average
$\log|x|$ over equidistributing Galois conjugates. Theorem~\ref{thm:height} uses
the same mechanism, with two differences. The bound is linear in the exponents
and uniform in $y$ of bounded degree. And the conjugates of the product itself
are compared with the product, so that every factor to be estimated occurs
twice and the factors of small degree cancel.

\begin{theorem}\label{thm:real}
Let $\Qtr$ be the field of all totally real algebraic numbers. For $d\ge2$ and
$s\ge1$ one can compute a positive rational $\eps'$ and the finite set
\[
 \{c\in\Qbar:[\Qtr(c):\Qtr]\le s,\ \kk(c)<\eps'\}
     =\{c\in\pc:[\Qtr(c):\Qtr]\le s\}.
\]
\end{theorem}

Here the extension of $\Qtr$ can vary. The theorem is a critical height gap over
a field of infinite degree, in the spirit of Ingram~\cite{Ingram} and of
Benedetto, Ingram, Jones and Levy~\cite{BIJL}, who proved bounded height and
finiteness for PCF maps over number fields of bounded degree. Noytaptim and
Petsche~\cite[Theorem 1]{NP} classified the totally real PCF parameters of
$z^d+c$. For $d=2$ they are $-2,-1,0$. Cangini and Fu~\cite[Section 3]{CanginiFu} give an alternative proof of the Noytaptim--Petsche list over $\Qtr$. Fili and Miner~\cite[Theorem 1]{FiliMiner} give a qualitative height gap from escape of the support of the equilibrium measure under local splitting, for a fixed rational map. Here the height is a parameter height, and the gap and the finite list are computable uniformly over bounded relative degree over $\Qtr$. See also Buff and
Koch~\cite[Proposition 1]{BK}. Sano~\cite[Theorem 1.1 and Corollary 1.3]{Sano}
gives the list in CM fields and over $\Q^{\rm ab}$. Ingram and
Mello~\cite[Theorem 1]{IM} prove finiteness for monic centered PCF polynomials of
fixed degree over $K_0(\mu_\infty)$, and G.-R.~Zhang~\cite[Theorems 1.1 and
1.2]{GRZ} proves finiteness and a positive critical height gap in polynomial
moduli over the maximal abelian extension of $K_0$.

\subsection{Classification of small points}
Both theorems rest on a rigidity statement. A sequence of algebraic points of an
irreducible variety is \emph{generic} if each proper closed subset contains only
finitely many terms. It is \emph{small} if the sum of the heights of its
coordinates tends to zero. We use the height $d\kk$ on a parameter line.

\begin{theorem}\label{thm:class}
Let $X$ be a nonempty irreducible closed subvariety of $\AG^n_\C$. The following
are equivalent.
\begin{enumerate}
\item $X$ contains a generic small sequence.
\item $X\cap\pc^n$ is Zariski dense in $X$.
\item $X$ is defined by equations of the forms
\begin{equation}\label{eq:special}
      x_j=b\quad(b\in\pc),\qquad x_j=\xi x_i\quad(\xi\in G).
\end{equation}
\end{enumerate}
\end{theorem}

Section~\ref{sec:small} proves this together with its mixed version for products
of parameter lines and dynamical lines (Theorem~\ref{thm:mixed}). For plane curves
Theorem~\ref{thm:class} is the theorem of Ghioca, Krieger, Nguyen and Ye in
every degree. For $d=2$ it is the theorem of DeMarco and Mavraki~\cite[Theorems
1.2 and 2.1]{DM}. Their proof uses the theorem of Luo~\cite[Theorem 1.1]{Luo} that
the boundary of the Mandelbrot set has no nontrivial local conformal symmetry.
Luo~\cite[Remark 1.2]{Luo} states that the result generalizes to the Multibrot
sets $M_d$ with the same proof. For $d>2$ the statement needs a modification, since
$M_d$ is invariant under the rotations $z\mapsto\xi z$ with $\xi\in G$, which are
local conformal symmetries. We do not know of a published statement of the
modified result. Given it, we expect that the argument of DeMarco and Mavraki
would yield Theorem~\ref{thm:class} for every $d$. We do not use Luo's theorem. We replace it
by an obstruction to a holomorphic function of two variables preserving the
boundary of $M_d$ (Lemma~\ref{lem:two}), which holds in every degree and
handles relations among three or more coordinates directly. In arbitrary degree
Theorem~\ref{thm:class} also follows from the relative dynamical Bogomolov
theorem of Ji and Xie~\cite[Theorem 1.4]{JiXieDAO}, a preprint of 17 December
2026 that is concurrent with this paper, together with the pair-projection
theorem~\cite[Theorem 1.1(2)]{GNY2} and the plane classification~\cite[Theorem
1.1]{GKNY}. The proof given here is independent of theirs, and it rests on the
boundary of the Multibrot set.

\subsection{An effective Zilber--Pink theorem}
Fix $d$ and polynomials $g_1,\ldots,g_b\in\Qbar[X]$ of degrees
$d_1,\ldots,d_b\ge2$, none of them exceptional, that is, none affinely
conjugate to a power map $z^e$ or to $\pm T_e$ with $T_e$ the Chebyshev
polynomial. Write $\Prep(g_k)$ for the set of preperiodic points of $g_k$ in $\C$
and $\Hd_{g_k}$ for its canonical height. We call the list \emph{pairwise
unrelated} if for $k\ne l$ there are no positive integers $u,v$ with $d_k^u=d_l^v$
and an irreducible curve in $\C^2$ projecting onto both factors that is
preperiodic under $(g_k^{u},g_l^{v})$. This holds when the degrees are pairwise
multiplicatively independent. It is a hypothesis on the input, and no algorithm
in this paper tests it.

The ambient space is $\AG^n=\AG^a\times\AG^b$ with $n=a+b\ge1$. The first $a$
coordinates $x_1,\ldots,x_a$ are \emph{parameter coordinates}, and the last $b$
coordinates $y_1,\ldots,y_b$ are \emph{dynamical coordinates}, with $y_k$ acted
on by $g_k$. Either block may be empty. On a parameter coordinate we use the
height $d\kk$, and on $y_k$ the height $\Hd_{g_k}$. We write $h^*$ for the height
attached to a coordinate.

\begin{definition}\label{def:special}
Choose sets $\Sigma_0\subset\Qbar$, stable under $G$ and containing $0$, and
$\Sigma_1,\ldots,\Sigma_b\subset\Qbar$. A \emph{special flat} is a nonempty subset
of $\AG^n_\C$ defined by finitely many equations of the forms
\begin{equation}\label{eq:constraints}
  x_i=\xi x_j\quad(i\ne j,\ \xi\in G),\qquad
  x_i=c\quad(c\in\Sigma_0),\qquad
  y_k=e\quad(e\in\Sigma_k).
\end{equation}
The \emph{standard} choice is $\Sigma_0=\pc$ and $\Sigma_k=\Prep(g_k)$.
\end{definition}

The ambient space is a special flat, defined by no equations. Every special flat
is an affine linear space. For a nonempty irreducible variety $Z\subset\AG^n_\C$
let $\cl Z$ be the smallest special flat containing $Z$, and define the
\emph{defect} $\delta(Z)=\dim\cl Z-\dim Z$. Let $Y\subset\AG^n_\C$ be locally
closed. A nonempty irreducible relatively closed subset $Z$ of $Y$ is
\emph{optimal} in $Y$ if every irreducible relatively closed subset of $Y$
strictly containing $Z$ has strictly larger defect. The \emph{degree} of a locally
closed set is the sum of the degrees of the irreducible components of its closure
in $\PP^n$. These notions are the usual ones of Bombieri, Masser and
Zannier~\cite{BMZ}, Zilber~\cite{Zilber} and Pink~\cite{Pink}. For the standard
choice and a pairwise unrelated list, Theorem~\ref{thm:mixed} shows that the
special flats are exactly the irreducible subvarieties containing a Zariski dense
set of points all of whose coordinates have height zero. Because the only
bivariate special relations are the rotations $x_i=\xi x_j$, there are no infinite
families of special correspondences. This is what makes the problem tractable.

\begin{theorem}\label{thm:zp}
Fix $d$, $a$, $b$ and a pairwise unrelated list $g_1,\ldots,g_b$ as above. There are
a recursive function $F$ and a computable function $\eta$ with positive rational
values, depending only on these data, with the following properties. Let $B\ge1$
and let $Y\subset\AG^n_\C$ be locally closed of degree at most $B$.
\begin{enumerate}
\item The sum of the degrees of the optimal subvarieties of $Y$ is at most
$F(B)$. This holds for the standard choice and for every choice of sets as in
Definition~\ref{def:special} contained in $\{h^*\le\eta(B)\}$ on each line.
\item If $Y$ is given by a Boolean combination of polynomial equations over
$\Qbar$, one can list the optimal subvarieties of $Y$ for the standard choice,
together with their defects and special closures. The same holds for sets in
$\{h^*\le\eta(B)\}$ with decidable membership.
\item If $Y$ is irreducible and contained in no proper special flat, then the
union of the sets $Y\cap T$, over all special flats $T$ with $\dim T+\dim Y<n$, is
contained in a proper Zariski closed subset of $Y$ of degree at most $F(B)$.
\end{enumerate}
\end{theorem}

The function $F$ is the recursion~\eqref{eq:recursion} below. It is recursive
because it is built from a function $A(B)$ that is given by a terminating search,
not by a formula. It is uniform in the complex coefficients of $Y$. For a suitable computable
$\theta\le\eta(B)$ membership in $\{h^*\le\theta\}$ is decidable
(Remark~\ref{rem:theta}).

Part~3 is the Zilber--Pink statement in its usual form, and in this setting it is
not hard. Because the only bivariate special relations are the rotations, the
qualitative statement reduces, by the projection argument of
Lemma~\ref{lem:projection}, to the classification of small points on coordinate
projections, that is, to the dynamical Andr\'e--Oort and Manin--Mumford theorems
of~\cite{GKNY,GNY2} together with Theorems~\ref{thm:class}
and~\ref{thm:mixed}. What is new is the rest. Part~1 bounds the optima of every
defect, not only the special points, by a computable function of the degree,
uniformly in the coefficients. Part~2 lists them. The allowance $\eta(B)$ is
computable and works for arbitrary sets of points of small height, chosen
independently on each line. Optima of positive defect need not be special. The
algorithm in part 2 must, for example, return a nonspecial curve when it is itself
the input. Example~\ref{ex:worked} below shows optima of positive defect on a line
that has one coordinate of each kind.

For the dynamical block alone, Ghioca and Nguyen~\cite[Conjecture 1.1(2)]{GN}
conjecture that for equal degrees and an irreducible $X$ of dimension $m$ such that
$X\cap\mathrm{Prep}[m+1]$ is Zariski dense in $X$, the variety $X$ lies in a
proper preperiodic subvariety. They call part (2) particularly challenging,
since no dynamical bounded height conjecture is known for preperiodic
subvarieties. Their conjecture also covers the related case, where diagonals,
graphs of iterates and commuting polynomials occur. That case is excluded here
and remains untouched by our method (Section~\ref{sec:scope}). In the unrelated case the conjecture follows from
Theorem~\ref{thm:zp}, together with the dynamical Manin--Mumford theorem, and
we obtain the following effective form. The qualitative implication is the unrelated case of~\cite[Conjecture 1.1(2)]{GN}, using the coordinate-flat classification~\cite[Theorem 1.1(2)]{GNY2}. The corollary provides a recursive degree bound on the containing closed locus.

\begin{corollary}\label{cor:gn}
Let $g_1,\ldots,g_n\in\Qbar[X]$ be nonexceptional, of a common degree and
pairwise unrelated, and let $\varphi=(g_1,\ldots,g_n)$ act on $\AG^n$. There is a
recursive function $F_\varphi$ with the following property. Let $X\subset\AG^n_\C$
be irreducible of dimension $m$ and degree at most $B$. Either $X$ lies in a proper
irreducible preperiodic subvariety of $\AG^n$, or the union of $X\cap T$ over all
irreducible preperiodic subvarieties $T$ of codimension at least $m+1$ lies in a
proper Zariski closed subset of $X$ of degree at most $F_\varphi(B)$. In particular
if $X\cap\mathrm{Prep}[m+1]$ is Zariski dense in $X$ then $X$ lies in a proper
irreducible preperiodic subvariety.
\end{corollary}

Here $\mathrm{Prep}[m+1]$ is the union of the irreducible preperiodic
subvarieties of codimension $m+1$. For parameter coordinates alone we obtain the
analogue of the bound of DeMarco and Mavraki~\cite[Theorem 1.3]{DM} for plane
curves.

\begin{corollary}\label{cor:dm}
For every $d\ge2$ there is a recursive function $M(d,B)$ such that, for every
$B\ge1$, every plane curve $C\subset\C^2$ of degree at most $B$, none of whose components is
a line $x=b$ or $y=b$ with $b\in\pc$ or a line $y=\xi x$ with $\xi\in G$, contains at
most $M(d,B)$ points of $\pc^2$.
\end{corollary}

DeMarco and Mavraki prove this for $d=2$ with a constant that depends only on the
degree and is not computable by their method. The count differs from that of Fu: Corollary~\ref{cor:dm} counts pairs of PCF parameters on a plane curve, that is, parameters for which two critical orbits are finite, and it extends the quadratic curve bound to all degrees with a recursive constant. Section~\ref{sec:consequences}
proves both corollaries and gives a worked example with one parameter coordinate
and two dynamical coordinates.

\medskip
Theorem~\ref{thm:zp} is the dynamical counterpart of the effective results for
mixed Shimura varieties. In December 2026 the Zilber--Pink conjecture was proved there.
OpenAI~\cite[Theorems 1.1 and 1.2]{OpenAIZP} proved that, for a fixed mixed Shimura
variety in a fixed projective embedding, the sum of the degrees of the optima of an
irreducible locally closed complex subvariety is bounded by a recursive function of
its degree. They also gave an algorithm listing the optima, their defects and
special closures at congruence level. Alp\"oge, an anonymous collaborator and
Claude stated pure and mixed versions with explicit bounds as Lean
theorems~\cite{AAC}, and Sutherland's page~\cite{Sutherland} records their
verification. The conclusions of Theorem~\ref{thm:zp} have the same strength as
those of~\cite[Theorems 1.1 and 1.2]{OpenAIZP}. The setting is not a mixed
Shimura variety, because a nonexceptional polynomial and the PCF locus are not
Shimura data, so the December theorems do not apply to it. The method also differs.
OpenAI pass from complex $Y$ to a single variety over $\Qbar$ through fiber powers of
the family of all $Y$ of bounded degree. Our determinant $\Delta_{I,B}$ on several
copies of the product plays the same role by removing the dependence on the complex
coefficients. It is cruder, but it needs no additivity of the defect.

A second general framework is that of Barroero and Dill~\cite{BarroeroDill},
who reduce the Zilber--Pink conjecture in a distinguished category to optimal
points. Our special flats do not form such a category once dynamical lines are
present. Their axiom of direct products produces the diagonal of a repeated line as
the image of a distinguished morphism, and so as a special subvariety. Here the
diagonal of a repeated dynamical line is not special, and it is precisely the
related situation that the method cannot treat. We use only the elementary
reductions of Section~\ref{sec:recursion}.

Finally, a sparse version. For parameter lines alone the bound of
Theorem~\ref{thm:zp} depends on the degree, and a bound in terms of the number of
terms is available. Put $U_n=\{x\in\AG^n:\ x_i\ne0,\ x_i\ne x_j\ (i\ne j)\}$. A
\emph{sparse equation with at most $r$ terms} is an equation
\begin{equation}\label{eq:sparsequation}
  \sum_{\nu=1}^r a_\nu\prod_{i}x_i^{u_{i\nu}}
          \prod_{i<j}(x_i-x_j)^{v_{ij\nu}}=0,
  \qquad a_\nu\in\C,\quad u_{i\nu},v_{ij\nu}\in\Z,
\end{equation}
considered on $U_n$. A special flat $S$ is \emph{contained} in a set of such
equations if $S\cap U_n$ is nonempty and contained in their common zero set.

\begin{theorem}\label{thm:sparsecount}
Let $b=0$. For $n\ge1$ and $r\ge2$ there are a recursive bound $N(d,n,r)$ and a
computable $\eta(d,n,r)>0$ with the following property. For every set, finite or
infinite, of sparse equations with at most $r$ terms each and arbitrary complex
coefficients and integer exponents, at most $N(d,n,r)$ special flats are maximal
among those contained in the set. This holds for the standard choice and for every
$G$-stable $\Sigma_0\ni0$ contained in $\{\kk\le\eta(d,n,r)\}$. For a finite set of
equations with algebraic coefficients, and for $\Sigma_0$ with decidable
membership, these flats can be listed. For a single equation, every optimal
subvariety of its zero set on $U_n$ other than an irreducible component is among
them.
\end{theorem}

The bound does not depend on the exponents, so the equations can have any degree.
Theorem~\ref{thm:sparsecount} is the analogue of Mann's theorem for special flats,
and it follows from Theorem~\ref{thm:sparse} by the same determinant device as
Theorem~\ref{thm:zp}. It has no counterpart in~\cite{DMhigher,JY}, whose bounds
depend on the degree. The components of a single equation can have unbounded total
degree, and the theorem says nothing about them. Example~\ref{ex:twoeq} shows that
for systems of two equations the number of proper optima of positive defect is not
bounded in terms of $n$ and $r$.

\subsection{Related work}
For plane curves the classification of Ghioca, Krieger, Nguyen and Ye was
extended by Favre and Gauthier~\cite[Theorem B]{FG}, who characterized the existence
of infinitely many simultaneous preperiodic specializations of two active
nonintegrable polynomial pairs on a curve over a number field, by proportional
heights and common semiconjugacies after iteration. They also classified special
curves in the cubic family~\cite{FGcubic}. Baker and DeMarco~\cite{BDspecial}
characterized the curves in the moduli space of critically marked polynomials
with infinitely many PCF maps by critical orbit relations. Ghioca, Krieger and
Nguyen~\cite{GKN} treated polynomial graphs in the plane of unicritical parameters
and showed that no polynomial has the Multibrot set as its filled Julia set.
DeMarco, Mavraki and Ye~\cite{DMY} bounded the geometry of PCF-special
subvarieties in moduli spaces. By~\cite[Theorem 1.3]{DM}, the number of quadratic
PCF pairs on a plane curve without a special component is bounded in terms of its
degree. See Scanlon~\cite[Theorem 2.4]{Scanlon} for the uniformity problem in
algebraic families.

For split maps on $(\PP^1)^n$, Medvedev and Scanlon~\cite{MS} described the
invariant subvarieties of split polynomial maps by pair projections. Ghioca,
Nguyen and Ye proved the dynamical Manin--Mumford and Bogomolov conjectures for
curves under split rational maps~\cite{GNY1} and for subvarieties of $(\PP^1)^n$
under nonexceptional split maps~\cite[Theorems 1.1 and 1.3]{GNY2}. Mavraki,
Schmidt and Wilms~\cite[Theorem 1.1]{MSW} proved a coincidence of heights on
hypersurfaces with a generic small sequence. Ghioca and
Nguyen~\cite{GNanomalous} proved structure and bounded height theorems for
dynamical anomalous subvarieties of $(\PP^1)^n$ under split maps, as an analogue of
the bounded height theorem of Habegger~\cite{Habegger} for anomalous intersections,
and the periodic cases of the dynamical Pink--Zilber conjecture in
\cite[Theorem 1.2]{GN}.

Two recent papers give uniform versions. DeMarco and Mavraki~\cite[Theorem
1.6]{DMhigher} bound the sum of the degrees of the components of the Zariski
closure of the preperiodic points on an irreducible subvariety of $(\PP^1)^N$ of
bounded degree projecting onto every factor, uniformly over all split rational
maps of bounded degrees. Ji and Yap~\cite[Theorem 1.4]{JY} bound the number of
preperiodic components for split maps of a common degree with at most one
exceptional factor, without the projection hypothesis. These bounds are not
computable and are uniform in the maps, which Theorem~\ref{thm:zp} is not. On the
dynamical block, at height zero, they give a qualitative form of part~1 of
Theorem~\ref{thm:zp}, once combined with the projection argument of
Section~\ref{sec:recursion} (Remark~\ref{rem:qualitative}). The statement of
DeMarco and Mavraki allows unequal degrees. For fixed maps the contribution here
is the recursive degree bound, the listing algorithm and the computable
small-height allowance, which also apply in the presence of parameter coordinates
and to nonmonic or nonintegral nonexceptional polynomials. Gauthier and
Taflin~\cite{GT} study uniformity and exceptional loci in spaces of
endomorphisms.

The comparison with the quantitative fundamental inequality of Mavraki and
Yap~\cite[Theorems 1.1 and 4.11]{MY} is the most delicate. For a polarized
endomorphism it puts all points of height below a fixed fraction of the height of a
variety $X$ into a proper subvariety $Z$ of explicitly bounded degree, in terms of
the degree of $X$, the height of the map and the canonical height of $X$. A split
map of a common degree on $(\PP^1)^n$ is polarized by $\mathcal O(1,\ldots,1)$. So
on the dynamical block, in common degree, their theorem gives a cut with explicit
constants wherever a positive lower bound for the canonical height of the variety
is available. With the maps fixed, geometric degree alone cannot bound a positive
canonical variety height from below. Vertical curves of degree one obtained from
an inverse orbit have positive heights tending to zero. If every coordinate
projection is dominant and all maps are nonexceptional polynomials of a common
degree, there is a computable positive lower bound for positive canonical variety
height in terms of the fixed maps and the Segre degree bound
(Proposition~\ref{prop:gap} below). The existence of such a bound, uniform in
the maps, follows from a height gap of Ji and Yap~\cite[Proposition 8.4]{JY}, which is stated for
non-weakly-special hypersurfaces; projecting onto minimal dependent coordinate
sets gives it for varieties with surjective coordinate projections.
The local comparisons below follow the usual construction of local canonical
heights~\cite[Section 3.2]{JY}. The quantitative fundamental
inequality~\cite[Theorem 4.11]{MY} gives a cut in the polarized setting once the
positive height of the variety is bounded from below. Here the cut is obtained by
a search with a strict height margin, which also covers the parameter and
unequal-degree cases.
Our bound comes from a terminating search, so on this
block we obtain computability and not explicit constants. Two cases do
not reduce to their theorem. The parameter height $\kk$ is not the canonical
height of a polarized endomorphism, because the skew product
$(c,z)\mapsto(c,z^d+c)$ is not a regular endomorphism of a projective variety.
Maps of multiplicatively independent degrees are not polarizable on $(\PP^1)^n$.
Remark~\ref{rem:qualitative} says this again where it is used.

For singular moduli and units, see the discussion after
Theorem~\ref{thm:height}. The rank of the group $U_N$ of units in the multiplicative group generated by the differences of postcritically finite parameters whose critical orbit has at most $N$ points is studied in \cite{LitUnits}, where $d^{2N}\ll_d\operatorname{rank}U_N\le N^2d^{2N}$ for every $d\ge2$ and $N\ge3$. Bérczes, Ostafe, Shparlinski and Silverman~\cite{BOSS} study
multiplicative dependence among iterated values of rational functions modulo
finitely generated groups, and Ostafe, Sha, Shparlinski and
Zannier~\cite{OSSZ} study it among values of rational functions. Their questions concern values
in one orbit, not parameters, so they bear on Corollary~\ref{cor:quad} only through
the use of $\sqrt\Gamma$. The formulation of Goel~\cite[Theorems A and B]{Goel}, a
Hexagon preprint, concerns critical or marked points of one family of
maps, while here each coordinate specifies its own map. Another Hexagon preprint
of Goel~\cite[Theorems B and C]{GoelPakovich} characterizes periodic curves in
products of lines by the genera of the components of their inverse images, and
shows that two maps whose forward orbits meet infinitely often have a common
iterate. This is the setting of the related case, which we do not treat.

\subsection{Ideas of the proofs}
There are two difficulties even for a fixed number of parameters. The equations can
have large powers of the same factors, and the coefficients can generate a
different field for each equation.

The first idea is a local obstruction. At a parabolic parameter, one boundary arc of
the connectedness locus has nearby boundary points off the arc. If a holomorphic
function of two variables mapped a product of boundary pieces into the boundary,
fixing one real component of its output would force the other component to be
constant along both pieces, by connectedness. This contradicts local
invertibility (Lemma~\ref{lem:two}). Combined with arithmetic equidistribution, it
proves that a generic sequence of small points exists only on special flats, for
dependences among three or more coordinates and for mixed pairs. For
two parameter coordinates, equidistribution gives equal heights on the curve and the
theorem of~\cite{GKNY} finishes.

The second idea is the method of effective cuts. A strict small section on a proper
subvariety of a product of lines leads, by Zhang's successive minima, to an integer
polynomial of modulus less than one on the connectedness locus. We use a single
denominator for all powers of the section. The polynomial is a certificate that a
search can find and a decision procedure can check. The ineffective inputs,
equidistribution and Zhang's minima, are used only to show that a certificate
exists. For dynamical lines whose polynomials have arbitrary algebraic
coefficients, the canonical metrics differ from the standard ones at finitely
many places. We use finite critical-orbit and dynamical iterates followed by a Segre--Veronese embedding into projective space. The ordinary projective height divided by the common multiple of the iterate degrees approximates the original height with an error that tends to zero. The section is required to beat this error by a strict margin. By allowing a small total escape rate we obtain computable bounds for
exceptional degrees and for the fraction of a joint orbit in an open box.

The third idea is to eliminate unknown coefficients by a determinant on several
conjugate tuples. For sparse relations, the determinant is a sum of products of
powers of differences with arbitrary exponents. Before comparing sizes of terms in
it, we collect columns whose exponent vectors differ by bounded amounts. A finite
recursion handles every such difference, including exact cancellation inside a
minor. For the height bound we fix the entries of small absolute degree, and then
choose a conjugation moving every orbit of large relative degree away from all the
original orbits. In the quotient of conjugate products each exponent to be
estimated occurs twice. For optimal subvarieties, the dimension of fibers of a
coordinate projection jumps along an optimum of positive defect. This gives a
nonzero polynomial of bounded degree that vanishes at the constants of the optimum.
The determinant of its monomials on several tuples is a fixed integer polynomial.
The effective cut reduces its zero set to equations of three simple kinds, and a
greedy choice of tuples avoids equations that link two copies of one line.

\subsection{Organization and notation}
Section~\ref{sec:boundary} proves the local obstruction on the boundary of the
connectedness locus. Section~\ref{sec:small} proves the classification of small
points, in the mixed form. Section~\ref{sec:effective} gives the orbit estimate in a box. Section~\ref{sec:sparse} proves Theorem~\ref{thm:sparse}
and Section~\ref{sec:heights} proves Theorems~\ref{thm:height} and~\ref{thm:real}.
Section~\ref{sec:recursion} proves the projection test and the recursion for
optimal subvarieties. Section~\ref{sec:cutting} gives the effective cut and proves
Theorem~\ref{thm:zp}. Sections
~\ref{sec:sparsecount} and~\ref{sec:consequences} prove Theorem~\ref{thm:sparsecount}
and the corollaries, and give the examples. Section~\ref{sec:scope} discusses related
maps and exceptional maps. All algorithms are termination results. We give no
estimates of running times.

Table~\ref{tab:notation} lists the symbols that occur in several sections. Each has
one meaning throughout.

\begin{table}[ht]
\small
\begin{tabular}{@{}p{4.6cm}p{10cm}@{}}
$d$, $G=\mu_{d-1}$ & degree of $z^d+c$, and the group of rotations \\
$\kk$, $\Hd_g$, $h^*$ & critical height, canonical height of $g$, height on a coordinate \\
$\pc$, $M_d$, $S_d$, $\omega_d$ & PCF parameters, connectedness locus, its boundary, harmonic measure \\
$\Gam$ & the real analytic arc of $S_d$ in Lemma~\ref{lem:arc} \\
$K$, $\Kg=K(G)$, $E$ & coefficient field, its extension by $G$, a number field \\
$t_j$, $X_j$, $c(X)$ & representatives, variables, tuple after substitution \\
$D(d,k,r)$, $\eps(d,k,r)$ & degree bound and height threshold of Theorem~\ref{thm:sparse} \\
$\Lambda$, $\beta$, $\eps_0$ & constants of Theorem~\ref{thm:height} \\
$\mathcal E$, $\ell_e$, $n_e$ & index set, linear forms and exponents in~\eqref{eq:collected} \\
$A_W$, $\eps_W$, $\rho_W$ & degree, height and proportion in Theorem~\ref{thm:box} \\
$\Phi$, $\mathcal K$, $\varsigma$ & a list of fixed constants, a compact set of directions, the number of rows in Section~\ref{sec:sparse} \\
$A_\Delta$, $\eps_\Delta$ & thresholds of Proposition~\ref{prop:det} \\
$a$, $b$, $n=a+b$ & numbers of parameter, dynamical and all coordinates \\
$g_k$, $\Prep(g_k)$ & the fixed polynomials and their preperiodic points \\
$C_g$ & comparison constant of a polynomial in Lemma~\ref{lem:local} below \\
$\vartheta$ & an attachment point of the arc $\Gam$ \\
$\Sigma_0,\Sigma_k$ & sets of special constants \\
$\cl Z$, $\delta(Z)$ & special closure and defect \\
$B$ & bound for the degree of $Y$ \\
$A(B)$, $\eta(B)$, $F(B)$ & cover bound, height allowance and degree bound of Theorem~\ref{thm:zp} \\
$H_B$ & number of hyperplanes in the recursion~\eqref{eq:recursion} \\
\end{tabular}
\caption{Notation used in several sections.}\label{tab:notation}
\end{table}

\section{The boundary of the connectedness locus}\label{sec:boundary}
Let $M_d$ be the compact set of parameters with bounded critical orbit and put
$S_d=\partial M_d$. A local feature of $S_d$ is used twice. It excludes certain
holomorphic functions on products of boundary pieces. It also gives simultaneous
avoidance of logarithmic level sets. Neither argument requires local
connectivity of $M_d$.

\begin{lemma}\label{lem:arc}
There is a regular real analytic arc $\Gam\subset S_d$ with a dense set of points
$\vartheta$, called \emph{attachment points}, having the following property. In every
neighborhood of $\vartheta$ there is a compact connected subset of $S_d$ containing $\vartheta$, a
subarc of $\Gam$ about $\vartheta$, and points outside the local arc arbitrarily close to
$\vartheta$.
\end{lemma}

The set $S_d$ contains the boundary of the hyperbolic component of the fixed point
and the boundaries of the satellite components attached to it. The lemma says
that at a dense set of parabolic points on the first boundary, the satellite
boundary leaves it. This is classical for $d=2$ (see Milnor~\cite{MilnorRays} for the results of
Douady and Hubbard). We give the argument for every $d$, since we need the
analytic structure.

\begin{proof}
We use Fatou's theorem that every attracting cycle of a polynomial attracts a
critical point. Here the only finite critical point is $0$. Hence $f_c$ has at most
one attracting cycle, and if it has one then $c\in M_d$. The fixed points of $f_c$
are the points $u$ with $u^d-u+c=0$. Take a short arc of
\[
                    c=u-u^d,\qquad |d u^{d-1}|=1,
\]
avoiding $d u^{d-1}=1$. The map from $u$ has nonzero derivative there. Choose the
arc short enough that $u=u(c)$ is holomorphic on a neighborhood and
$\lambda(c)=d u(c)^{d-1}$ is a local coordinate. Every point with $|\lambda|\le1$
lies in $M_d$. Indeed for $|\lambda|<1$ the fixed point attracts, and the points
with $|\lambda|=1$ are limits of these. When $\lambda$ is a root of unity the
parameter is parabolic. By Eberlein, Mukherjee and
Schleicher~\cite[Theorem 1.1(2)]{EMS} it is the landing point of a parameter ray,
hence belongs to $S_d$. The fixed-point arc $\Gam$, given locally by
$|\lambda|=1$, lies in $S_d$ by density of roots of unity and closedness. Choose $\vartheta$
with $\lambda(\vartheta)$ of exact order $q>1$.

We construct a second curve through the parameter $\vartheta$. Near $(\vartheta,0)$ set
\[
       P(c,w)=\frac{f_c^q(u(c)+w)-u(c)-w}{w}.
\]
This function is holomorphic at $w=0$ and $P(c,0)=\lambda(c)^q-1$ has a simple zero
at $\vartheta$. The implicit function theorem writes $P=0$ as $c=C(w)$. The germ $C$ is
nonconstant since $P(\vartheta,w)$ is a nonzero polynomial. After a holomorphic change of
parameter we have
\begin{equation}
                c=\vartheta+t^e,\qquad z=u(c)+w(t),\qquad
                w(0)=0,\quad w'(0)\ne0                       \label{eq:para}
\end{equation}
for some $e\ge1$. Indeed write $C(w)-\vartheta=w^e V(w)$ with $V(0)\ne0$ and take
$t=w V(w)^{1/e}$. The point $z$ has exact period $q$ for all small nonzero $t$. For
every proper divisor $a$ of $q$, the analogous quotient for $f_c^a$ has nonzero
value $\lambda(\vartheta)^a-1$ at $(\vartheta,0)$.

The multiplier $m(t)=(f_{b+t^e}^q)'(z)$ is holomorphic with $m(0)=1$. It cannot be
identically $1$. Otherwise the discriminant of $f_c^q(Z)-Z$ would vanish on an open
set, while at $c=0$ the polynomial $Z^{d^q}-Z$ is squarefree. A local coordinate
$v$ at zero makes $\log m(t)=v^s$ with $s\ge1$. Thus $|m|=1$ consists locally of
finitely many radial segments in the $v$-plane. On each segment the values of $m$
that are roots of unity are dense. Each such value gives a parabolic parameter, so
the images of the entire segments under~\eqref{eq:para} lie in $S_d$.

Suppose every such image is contained in $\Gam$ near $\vartheta$. Take a small disk $\Delta$
about $\vartheta$ in which $\Gam$ separates the connected sides $\Delta^-=\{|\lambda|<1\}$
and $\Delta^+=\{|\lambda|>1\}$, and such that all points of $\{|m|=1\}$ over
$\Delta$ map into $\Gam$. There are arbitrarily small $t$ with $|m(t)|<1$, since
$m$ is open. The set of such $t$ is open and $\Gam$ has empty interior, so
there are arbitrarily small $t$ with $|m(t)|<1$ and $c=\vartheta+t^e\notin\Gam$. For
such $t$ the parameter $c$ has an attracting $q$-cycle. It cannot lie in
$\Delta^-$, where the fixed point is attracting, since $f_c$ has only one
critical point to attract. So $c\in\Delta^+$. Let $c_1$ be any point of $\Delta^+$ and join $c_0=\vartheta+t_0^e$
with $|m(t_0)|<1$ to $c_1$ by a path in $\Delta^+$. The map $t\mapsto \vartheta+t^e$ is a
covering of the punctured disk, so the path lifts to a path starting at $t_0$.
Along the lift, $|m|\ne1$, since the image points lie off $\Gam$. The set of
parameters on the lift where $|m|<1$ is open by continuity, and closed since
$|m|=1$ does not occur. Hence $|m|<1$ along the whole lift, and $c_1$ has an
attracting cycle. The entire side $\Delta^+$ therefore lies in $M_d$. So does
$\Delta^-\cup\Gam$, and $\vartheta$ lies in the interior of $M_d$. This contradicts $\vartheta\in S_d$.

Consequently some segment image leaves the arc arbitrarily close to $\vartheta$. Truncate
this segment and the fixed-point arc inside the prescribed neighborhood and take
their union in parameter space. This gives the required connected set.
\end{proof}

\begin{lemma}\label{lem:two}
Let $\gamma$ be a regular real analytic arc through a point $u_0\in\C$, let $\vartheta$ be an
attachment point, and let $T\subset\C$ be closed with empty interior. No
holomorphic function $F(u,v)$ near $(u_0,\vartheta)$ with $F_u(u_0,\vartheta)F_v(u_0,\vartheta)\ne0$ maps every
point of $\gamma\times S_d$ near $(u_0,\vartheta)$ into $T$.
\end{lemma}

\begin{proof}
Parametrize $\gamma$ by $u=\gamma(s)$ for real $s$ near zero, with $\gamma(0)=u_0$ and
$\gamma'(0)\ne0$. Apply a complex affine isometry in the output so that
$H(s,v)$, the transformed value of $F(\gamma(s),v)$, vanishes at $(0,\vartheta)$ and
$\partial_s\operatorname{Re}H(0,\vartheta)\ne0$. The transformed target $T'$ has empty
interior. Use the real implicit function theorem to solve
\[
         \operatorname{Re}H(s,v)=t,\qquad s=s(t,v),\qquad
         V(t,v)=\operatorname{Im}H(s(t,v),v)
\]
on a product of a real interval about zero and a disk about $\vartheta$. Let $\Omega$ be the
compact connected subset of $S_d$ from Lemma~\ref{lem:arc} in this disk. For every
$t$ the points $t+iV(t,v)$ with $v\in\Omega$ lie in $T'$. If $V(t_0,\cdot)$ took two
values on $\Omega$, the connected image would contain an interval, and by continuity
the same interval would lie in $\{V(t,\cdot)\}$ for all $t$ near $t_0$. Then $T'$
would contain an open rectangle. Hence $V(t,\cdot)$ is constant on $\Omega$ for every
$t$. In particular $V(0,\cdot)=0$ on $\Omega$.

The real differential of $V(0,\cdot)$ at $\vartheta$ is nonzero. In the direction
$i/H_v(0,\vartheta)$ the change in $\operatorname{Re}H$ at fixed $s$ is zero, hence the
differential of $s(0,\cdot)$ is zero in that direction. The change in
$\operatorname{Im}H$ is one. The zero set of $V(0,\cdot)$ near $\vartheta$ is therefore a
single regular real arc. It contains the fixed-point subarc of $\Gam$ through $\vartheta$,
so by the inverse function theorem it coincides with that subarc. But $\Omega$ has
points off the arc arbitrarily close to $\vartheta$, by Lemma~\ref{lem:arc}. This
contradiction proves the lemma.
\end{proof}

\begin{lemma}\label{lem:avoid}
Let $\ell_e$ be finitely many nonconstant complex affine linear forms in $v\ge1$
variables, no two proportional. Let a finite list of tests consist of nonzero
complex polynomials and expressions
\begin{equation}
                   A_0+\sum_e t_e\log|\ell_e|,\qquad
                   A_0,t_e\in\mathbb R,\quad (t_e)_e\ne0.       \label{eq:logtest}
\end{equation}
There is a point of $S_d^v$ at which every form and every test is nonzero. They
stay bounded away from zero on a compact neighborhood of the point.
\end{lemma}

\begin{proof} Include the forms in the polynomial tests. In one variable absorb
constants into $A_0$. Each logarithmic test $H$ has
\[
              2\frac{\partial H}{\partial z}
                           =\sum_e \frac{t_e}{z-\vartheta_e}
\]
with distinct $\vartheta_e$. This rational function is nonzero by its residues. Delete the
finitely many poles and critical points of the tests, and all the zeros of the
polynomial tests. Choose a short open subarc of $\Gam$ avoiding this finite set, and
a closed subarc of positive length in its interior. Each test restricts to a real
analytic function on the open arc. Unless identically zero there it has only
finitely many zeros on the closed subarc. By Lemma~\ref{lem:arc} choose an
attachment in the interior of the closed subarc avoiding those zeros for all the
tests. Each test vanishing identically on the arc has nonzero differential at the
attachment. Thus its local zero set is precisely the arc. Now take a point of $S_d$
arbitrarily close to the attachment off that arc by Lemma~\ref{lem:arc}. All tests
are nonzero there for a sufficiently close choice.

Induct on $v$. Put $z=x_v$ and $x'=(x_1,\ldots,x_{v-1})$. For every polynomial test
pick a nonzero coefficient in its expansion in $z$ and require its nonvanishing in
$x'$. Every form involving $z$ can be uniquely written as $a_e(z-p_e(x'))$ with
$a_e\ne0$. Distinct such forms have different affine functions $p_e$, since
proportional forms have been excluded. Include the nonzero polynomials $p_e-p_f$
for every pair. Keep all tests \eqref{eq:logtest} with no nonzero coefficient on a
form involving $z$. Apply induction in $x'$ with the forms independent of $z$ and
these requirements. After this choice every remaining polynomial in $z$ is nonzero
and every remaining logarithmic test has distinct poles with some nonzero residue.
The one-variable step finishes the induction. Continuity gives the compact
neighborhood.
\end{proof}

\section{Small points in products of lines}\label{sec:small}

In this section we consider a product of $n$ lines. Each coordinate is either a
\emph{parameter coordinate}, on which $c$ stands for $z^d+c$, or a
\emph{dynamical coordinate} for one of fixed nonexceptional polynomials
$g_1,\ldots,g_b\in\Qbar[X]$ of degrees $d_k\ge2$. The list may be empty. In
Theorem~\ref{thm:mixed}(1) the lines may repeat. Coordinates of the same
dynamical line are called \emph{copies}. The heights are those of the introduction.

\begin{theorem}\label{thm:mixed}
Let $V$ be an irreducible closed subvariety of $\AG^n_\C$.
\begin{enumerate}
\item If $V$ contains a generic small sequence, then no minimal algebraically
dependent set of coordinate functions on $V$ contains coordinates of both kinds.
\item Suppose that the $g_k$ are distinct and pairwise unrelated, and that no
dynamical line repeats. Then the following are equivalent.
\begin{enumerate}
\item[(i)] $V$ contains a generic small sequence.
\item[(ii)] The set of points of $V$ all of whose coordinates have height zero is
Zariski dense in $V$.
\item[(iii)] $V$ is a special flat for the standard choice.
\end{enumerate}
\end{enumerate}
\end{theorem}

For $b=0$ part~(2) is Theorem~\ref{thm:class}, for which no unrelatedness is
needed. For marked graphs with a common degree, Ji and Xie~\cite[Theorem
1.4]{JiXieDAO} identify dense zero-height points with dense arbitrarily small
points and with equality of two ranks. That theorem and the pair-projection
theorem~\cite[Theorem 1.1(2)]{GNY2} exclude mixed circuits of size at least three
when the degrees admit a common iterate degree. The boundary argument below
proves the mixed separation for arbitrary degrees. The proof occupies the rest of
the section.

\subsection{Algebraic points}
We use the following facts repeatedly. A sequence of algebraic points of $V$ is
generic if each proper closed subset of $V$ over $\C$ contains only finitely many
terms.

\begin{lemma}\label{lem:algebraic}
Let $V\subset\AG^n_\C$ be irreducible and closed. (a) If $V$ contains a Zariski
dense set of algebraic points, then $V$ is defined over $\Qbar$. (b) If $V$ is
defined over $\Qbar$ and contains a Zariski dense set of algebraic points, then
$V$ contains a generic sequence of algebraic points, which can be chosen from any
given dense set.
\end{lemma}

\begin{proof}
(a) In any given degree finitely many evaluation conditions at algebraic points
span the row space of all such conditions on the coefficients of a polynomial of
that degree. Apply this to generators of the ideal. (b) Enumerate the proper closed
subsets of $V$ defined over $\Qbar$ and choose the $m$th term outside the first
$m$ of them. This sequence is generic also over $\C$. Indeed a polynomial relation
on a subsequence can be split into relations over $\Qbar$ by expanding its
coefficients in a basis of their finite linear span over $\Qbar$, and one of them is
nonzero on $V$.
\end{proof}

\subsection{Metrics and measures}
Let $\omega_d$ be the harmonic measure on $M_d$ viewed from infinity. Its support
is $S_d$. On the projective parameter line take the adelic metric
$\overline A$ on $\mathcal O(1)$ obtained as
\begin{equation}
           \lim_{N\to\infty} d^{1-N} P_N^*
                      \overline{\mathcal O}(1)_{\rm sup}.       \label{eq:metric}
\end{equation}
Each map is a morphism of degree $d^{N-1}$ with monic polynomial and integral
coefficients. At finite places the local weight on the affine chart is
$\log^+|c|_v$ at every stage. At infinity the weights $d^{1-N}\log^+|P_N|$ converge
uniformly after subtracting the standard weight. This is the parameter line case
of~\cite[Lemma 3.2, Proposition 3.3, Theorem 3.4 and Proposition 3.5]{GKNY}. The
limit is nef. Indeed the standard adelic bundle is nef, being the usual model with
nonnegative point heights and semipositive metric. Its maximum norm at infinity can
also be obtained by uniform approximation with the weights
$(2j)^{-1}\log(1+|z|^{2j})$. Pullback, positive rational scaling and the uniform
limit in~\eqref{eq:metric} preserve nefness. At finite $c$ the height is
$d\,\widehat h_{f_c}(0)$, nonnegative and zero on PCF parameters. At infinity in
the parameter line the height is zero. The complex weight on the affine line is the
Green function $G_{M_d}$ of $M_d$ by~\cite[Proposition 3.3]{BD}. Its curvature
measure is $\omega_d$, of total mass one, with continuous local potentials.

For a dynamical line the metric is built in the same way. Its local weights
differ from the standard ones at finitely many places, and the following
elementary estimates control the difference. We use absolute logarithmic heights
and normalized local weights $n_v/[E:\Q]$ in sums over the places $v$ of a number
field $E$.

\begin{lemma}\label{lem:local}
Let $E$ be a number field and $g=\sum_{j=0}^ea_jX^j\in E[X]$ with $e\ge2$ and
$a_e\ne0$.
\begin{enumerate}
\item[(a)] For every place $v$ of $E$ there is a computable real $c_v\ge0$ with
\[
 \big|\log^+|g(z)|_v-e\log^+|z|_v\big|\le c_v\qquad(z\in\C_v),
\]
and $c_v=0$ when $v$ is finite, every $a_j$ is integral at $v$ and $a_e$ is a
unit at $v$.
\item[(b)] Let $C_g$ be a rational upper bound for $\sum_v(n_v/[E:\Q])c_v$. For
$z\in\Qbar$ and $l\ge0$,
\[
 |h(g(z))-e\,h(z)|\le C_g,\qquad
 \big|e^{-l}h(g^l(z))-\Hd_g(z)\big|\le\frac{C_g}{(e-1)e^l}.
\]
\item[(c)] For $c\in\Qbar$ and $l\ge1$,
\[
 \big|d^{1-l}h(P_l(c))-d\kk(c)\big|\le\frac{2d^{1-l}}{d-1}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At a finite place of the stated kind, $|z|_v\le1$ gives $|g(z)|_v\le1$, and
$|z|_v>1$ gives $|g(z)|_v=|z|_v^e$, since the leading term then dominates
strictly. Take $c_v=0$. At any other place put
$U_v=\max(1,(e+1)\max_j|a_j|_v)$. Then
$\log^+|g(z)|_v\le\log U_v+e\log^+|z|_v$. Choose a rational $R_v\ge1$ larger
than every $(2e|a_j/a_e|_v)^{1/(e-j)}$ with $j<e$. For $|z|_v>R_v$ each lower
term has absolute value less than $|a_e|_v|z|_v^e/(2e)$, so
$|g(z)|_v\ge|a_e|_v|z|_v^e/2$. For $|z|_v\le R_v$ we have
$\log^+|g(z)|_v\ge0\ge e\log^+|z|_v-e\log R_v$. Hence
$c_v=\max(\log U_v,\ e\log R_v,\ \log(2/|a_e|_v))$ works. The places where
$c_v$ may be positive are the archimedean ones and the finitely many primes at
which some $a_j$ is not integral or $a_e$ is not a unit. They are computable
from the fractional ideals generated by the coefficients.

(b) Compute in a number field $F\supseteq E(z)$. The places of $F$ over $v$ carry
the same bound $c_v$, and their normalized weights add up to $n_v/[E:\Q]$.
Summing (a) gives the first inequality. Applying it to $g^j(z)$ and dividing by
$e^{j+1}$ bounds consecutive terms of $e^{-j}h(g^j(z))$ by $C_ge^{-j-1}$. The sum
over $j\ge l$ is $C_g/((e-1)e^l)$.

(c) At a finite place, $|c|_v\le1$ makes every $P_j(c)$ integral, and
$|c|_v>1$ gives $|P_j(c)|_v=|c|_v^{d^{j-1}}$. In both cases
$\log^+|P_{j+1}|_v=d\log^+|P_j|_v$ for $j\ge1$. At an archimedean place this
identity holds up to $\log4$. For $|c|\le3$ this follows from
$P_{j+1}=P_j^d+c$ and the triangle inequality in both directions. For $|c|>3$ we
have $|P_j|\ge|c|$ by induction, so $|c/P_j^d|\le1/3$. Thus
$|h(P_{j+1}(c))-d\,h(P_j(c))|\le\log4<2$. Telescoping as in (b) gives (c),
since $d^{1-l}h(P_l(c))$ tends to $d\kk(c)$.
\end{proof}

Let $g\in\Qbar[X]$ have degree $e\ge2$ and let $E$ be a number field containing
its coefficients. The homogenized iterates $g^l$ are morphisms of $\PP^1_E$,
since the leading coefficient does not vanish. We use the limit of
$e^{-l}(g^{l})^*\overline{\mathcal O}(1)_{\sup}$. By Lemma~\ref{lem:local}(a),
applied to $g^l(z)$, the weights $e^{-l}\log^+|g^l(z)|_v$ differ from
$\log^+|z|_v$ by uniformly convergent bounded functions. These differences are
continuous at infinity, since $\log^+|g(z)|_v-e\log^+|z|_v$ tends to
$\log|a_e|_v$ there. At all but finitely many places they vanish. The limit is
therefore an adelic metric, and it is nef by pullback, scaling and uniform limit
as above. Its height is $\Hd_g$. At an archimedean place given by an embedding
$\sigma$ of $E$, the weight is the escape rate of the conjugate polynomial
$\sigma(g)$. For the inclusion $E\subset\C$ it is
$G_g(z)=\lim e^{-l}\log^+|g^l(z)|$. It is continuous and nonnegative, vanishes
exactly on the filled Julia set $K(g)$, and is harmonic off $K(g)$, with a
logarithmic pole at infinity. Its curvature measure $\mu_g$ is the equilibrium
measure. Its support is the Julia set $J(g)=\partial K(g)$, by the minimum
principle. Statements below about $K(g)$, $J(g)$ and $\mu_g$ at an archimedean
place refer to the conjugate polynomial at that place. The set $M_d$ is the same
at every archimedean place, since $P_l$ has integer coefficients.

For a coordinate $i$ we write $B_i$ for $M_d$ or $K(g_k)$, $S_i$ for its boundary,
$G_i$ for the archimedean weight and $\nu_i$ for $\omega_d$ or $\mu_{g_k}$. At a
place $w$ we write $G_w$ for the weight of the metric at $w$. It equals $G_i$ at
an archimedean place. At a finite place it is the limit weight above, equal to
$\log^+|\cdot|_w$ for parameter coordinates and at all but finitely many places
for dynamical coordinates. Each
$S_i$ is a closed set with empty interior, and it is infinite. Call a tuple of
parameter coordinates \emph{separated} if $x_i^{d-1}\ne x_j^{d-1}$ for all
$i\ne j$.

\subsection{Equidistribution}
Let $\overline V$ be an irreducible projective variety of dimension $l\ge1$ over a
number field $E$ containing $\sqrt{-1}$ and the coefficients of the $g_k$. Let $\psi_1,\ldots,\psi_N:\overline V\to\PP^1$
be morphisms, each the coordinate of a parameter line or of a dynamical line.
Let $\mathcal J$ be a nonempty set of subsets $J$ of $\{1,\ldots,N\}$ with $l$
elements, such that each map $p_J=(\psi_k)_{k\in J}:\overline V\to(\PP^1)^l$ is
dominant, hence generically finite. Suppose that $\overline V$ carries a generic
sequence of points with $\sum_kh^*(\psi_k)\to0$. Examples are a hypersurface of
$\AG^{l+1}$ with its coordinates, where $\mathcal J$ consists of the sets omitting
one coordinate, a smooth projective curve with two nonconstant functions, where
$l=1$, and the full product $(\PP^1)^l$ with $J$ the set of all coordinates.

\begin{lemma}\label{lem:supports}
At every place of $E$ the Galois orbits of the sequence equidistribute towards
a probability measure $\mu$ that does not depend on $J\in\mathcal J$. On a
nonempty open subset of $\overline V(\C)$ on which every $p_J$ is a local
biholomorphism, $\mu=p_J^*\big(\bigotimes_{k\in J}\nu_k\big)/\deg p_J$ at the
archimedean places. In particular the sets $p_J^{-1}\big(\prod_{k\in J}S_k\big)$
coincide for all $J$ on that open set.
\end{lemma}

\begin{proof}
Let $\overline L_J$ be the pullback by $p_J$ of the sum of the $l$ metrized bundles
of the retained factors. It is nef, and its underlying bundle is big of geometric
degree $l!\deg p_J$, being the pullback of an ample bundle by a generically finite
morphism. Its essential minimum is zero, by nonnegativity of the heights and the
small sequence. Yuan and Zhang~\cite[Theorem 5.3.3]{YZ} bound the normalized height
of $\overline V$ between that minimum divided by $l+1$ and the minimum itself.
Thus the sequence has heights tending to the height of $\overline V$. Theorem 5.4.3
of~\cite{YZ} gives equidistribution at every place towards
\begin{equation}
             \mu_J=\frac{c_1(\overline L_J)^l}{l!\deg p_J}.           \label{eq:prob}
\end{equation}
All these probability measures agree since the sequence and its Galois orbits are
the same. On a smooth open chart where $p_J$ is biholomorphic, in the coordinates
of $p_J$ each term of the curvature sum comes from one coordinate. Only the $l!$
products involving all coordinates survive. This computation works for continuous
potentials by locally smoothing each one-variable potential, or by successive
integration in the separate coordinates. The support on that chart consists exactly
of the points that project into $\prod_{k\in J}S_k$.
\end{proof}

\begin{corollary}\label{cor:joint}
Let $b=0$ and fix a number field $F$. For a separated small sequence of tuples in
$\AG^v$ whose coordinates individually escape every finite set, the simultaneous
$F$-orbit probability measures converge to $\omega_d^{\otimes v}$.
\end{corollary}

\begin{proof}
If a proper closed subset contains an infinite subsequence as in the statement,
take an irreducible one of minimal dimension with that property. The
subsequence in it is generic on that component by minimality, but the equations
\eqref{eq:special} of Theorem~\ref{thm:class}(3) are impossible for these terms,
since the tuples are separated and no coordinate stays in a finite set. By
Theorem~\ref{thm:class} this contradicts the existence of a generic small
sequence on a proper component. Thus the sequence is generic. Apply
Lemma~\ref{lem:supports} on the full product with the identity projection, which
gives the limit $\omega_d^{\otimes v}$ at the place $\infty$ over $F(i)$. For a
real embedding of $F$ one may first work over $F(i)$. The $F$-orbit measure
averages the $F(i)$-orbit measures of the finitely many translates by fixed coset
representatives. Each translated sequence again satisfies the hypotheses since
field automorphisms permute $G$ and preserve $\kk$. The limit is the same.
\end{proof}

Thus a rational open box meeting $S_d^v$ eventually contains a conjugate of each
tuple over $F$. Section~\ref{sec:effective} makes this effective over $\Q$.

\subsection{Three or more coordinates}
\begin{proposition}\label{prop:three}
Let $V$ be as in Theorem~\ref{thm:mixed} and suppose that $V$ contains a generic
small sequence. Then no minimal algebraically dependent set of coordinate functions
on $V$ has at least three elements and contains a parameter coordinate.
\end{proposition}

\begin{proof}
Suppose that such a set exists. Project $V$ to these coordinates. The closure $V'$
of the image is an irreducible hypersurface in $\AG^{l+1}$ with $l\ge2$ defined over
a number field, by Lemma~\ref{lem:algebraic}, and the image of the sequence is
generic and small. By minimality each projection $p_j$ omitting one coordinate is
dominant, hence generically finite, and every variable occurs in an irreducible
defining polynomial $F$. Choose a parameter coordinate $x$, another coordinate $y$
and a third coordinate $z$. Since every variable occurs in $F$, no partial
derivative vanishes identically on $V'$. Hence there is a nonempty Zariski open
subset of $V'$ on which all partial derivatives are nonzero and all $p_j$ are local
biholomorphisms. Its image under the projection omitting $y$ contains a nonempty
Zariski open subset of $\AG^l$. A product of infinite subsets of the line is
Zariski dense, by the univariate root bound in succession. So we may choose a point
of this open subset with $x$ an attachment point $\vartheta$ of Lemma~\ref{lem:arc} and all
other coordinates in their sets $S_k$. Lift it to a point $P$ of $V'$.

Near $P$ solve $F=0$ for $y=\phi(x,\ldots)$. Keep all coordinates but $x$ and $y$
fixed and let $x$ run along $\Gam$. These points have all coordinates other than $y$
in their sets $S_k$. By Lemma~\ref{lem:supports} for the projections omitting $y$
and $x$, the coordinate $y$ lies in $S_y$. Since $\phi_x=-F_x/F_y\ne0$, we obtain a
regular real analytic arc $\gamma\subset S_y$ through $y(P)$.

Now solve $F=0$ for $z=\psi(x,y,\ldots)$ near $P$, keeping the other coordinates
fixed. Here $\psi_x\psi_y\ne0$. For every nearby pair with $x\in S_d$ and $y\in S_y$
the point has all coordinates other than $z$ in their sets. Lemma~\ref{lem:supports}
for the projections omitting $z$ and $x$ gives $z\in S_z$. In particular $\psi$ maps
every point of $\gamma\times S_d$ near $(y(P),x(P))$ into $S_z$. This contradicts
Lemma~\ref{lem:two}, with $T=S_z$.
\end{proof}

The proof uses only the presence of one parameter coordinate. For parameter
coordinates alone it handles every relation among three or more coordinates.

\subsection{Two coordinates}
\begin{proposition}\label{prop:two}
Let $V$ be as in Theorem~\ref{thm:mixed} and suppose that $V$ contains a generic
small sequence. Let $\{x,y\}$ be a minimal algebraically dependent set of two
coordinate functions on $V$, with $x$ a parameter coordinate. Then $y$ is a
parameter coordinate and $y=\xi x$ on $V$ for some $\xi\in G$.
\end{proposition}

\begin{proof}
Let $C$ be the smooth projective model of the closure of the image of $V$ in
$\AG^2$ under $(x,y)$, over a number field $E\ni\sqrt{-1}$ containing the
coefficients of the $g_k$. The functions $x,y$ on
$C$ have degrees $p,q>0$, since neither is constant. Lift the sequence to $C$,
discarding finitely many terms. Write $G_x$ and $G_y$ for the archimedean weights
of the two lines and $h_x,h_y$ for their heights, so $h_x=d\kk$. By
Lemma~\ref{lem:supports} with $l=1$ the measures $x^*\nu_x/p$ and $y^*\nu_y/q$ agree,
and so do their analogues at finite places. At a place $w$ put
\[
     \Psi_w=q\,G_{x,w}(x)-p\,G_{y,w}(y),
\]
where $G_{x,w}$ and $G_{y,w}$ are the weights of the two metrics.

Let $w$ be archimedean. Then $\Psi_w$ is harmonic off the poles. Off the poles and
the ramification points of $x$ and $y$, the common support of the two measures is
$x^{-1}(S_x)=y^{-1}(S_y)$, and both weights vanish there. Take a small disk of
regular values of $x$ meeting $\Gam$ and avoiding the images of poles and
ramification points of both maps. Work on one branch of $x^{-1}$ over it. If
$\Psi_w$ were nonconstant there, its critical points would be isolated. At an
attachment point on $\Gam$ that is not critical, the zero set of $\Psi_w$ would be a
single regular arc. It would contain $\Gam$ and the points of $S_d$ off $\Gam$ near
the attachment point, by Lemma~\ref{lem:arc}. This is impossible. Hence $\Psi_w$
vanishes on an open set, and so on the connected complement of finitely many points
of $C$. The logarithmic singularities give $q(x)_\infty=p(y)_\infty$.

Identify the $q$-th power of the first bundle with the $p$-th power of the second
through the sections with this common divisor. The difference of the metrics is then
continuous on $C^{\rm an}_w$ at every place. At a finite place its Laplacian
vanishes, so it is constant by the maximum principle on a compact connected curve,
as in Favre and Gauthier~\cite[Section 5.2.2]{FG}. It is zero at archimedean
places, and zero at all but finitely many places by spreading out. Hence
$q\,h_x(x(P))-p\,h_y(y(P))$ is constant on the algebraic points of the finite part
of $C$. The small sequence shows that the constant is zero:
\begin{equation}\label{eq:heights}
   q\,h_x(x(P))=p\,h_y(y(P)).
\end{equation}

\emph{Both coordinates are parameter coordinates.} Then $q\kk(x)=p\kk(y)$ on
$C$. The map $x$ is surjective onto the projective line, so infinitely many PCF
values of $x$ avoid all images of excluded points. Each gives a simultaneous PCF
pair. By Ghioca, Krieger, Nguyen and Ye~\cite[Theorem 1.1]{GKNY}, the image curve
is $y=\xi x$ with $\xi\in G$, since neither coordinate is constant.

\emph{$y$ is a dynamical coordinate for $g$ of degree $e$.} Let $W\subset C\times C$
be a component of the curve $\{(P,P'):y(P')=g(y(P))\}$ dominating the first factor.
It exists because $y$ is finite and surjective. It also dominates the second factor,
since $y$ is nonconstant. Let $e_1,e_2$ be the degrees of the projections $W\to C$.
The closure $\Gamma_W$ of the image of $W$ under $(x(P),x(P'))$ is a curve with both
projections nonconstant. There are infinitely many algebraic $P$ with
$x(P)\in\pc$. Discard the images under the first projection of the finitely many points of $W$ at which any of $x(P),y(P),x(P'),y(P')$ has a pole. For each remaining $P$ and each $(P,P')\in W$, \eqref{eq:heights} shows
that $y(P)$ is preperiodic, hence so is $y(P')=g(y(P))$. By~\eqref{eq:heights}
again, $x(P')$ is PCF. Thus $\Gamma_W$ contains infinitely many PCF pairs.
By~\cite[Theorem 1.1]{GKNY}, $x(P')=\xi x(P)$ on $W$ for some $\xi\in G$. Comparing
degrees, $pe_2=pe_1$. But $y(P')=g(y(P))$ gives $qe_2=eqe_1$ with $e\ge2$. This
contradiction rules out a dynamical $y$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:mixed}}
\begin{proof}
(1) Let $S$ be a minimal algebraically dependent set containing both kinds.
Proposition~\ref{prop:three} excludes $|S|\ge3$. If $|S|=2$ it contains a parameter
coordinate, and Proposition~\ref{prop:two} excludes a dynamical partner.

(2) The implication (iii)$\Rightarrow$(ii) holds because $\pc$ and each
$\Prep(g_k)$ are infinite, so every special flat for the standard choice contains a
dense set of points of height zero. For $\pc$, note that for each prime $l$, $P_l$
has degree $d^{l-1}$ and a simple zero at zero, since $P_l(c)=c+O(c^d)$. Any other
root has $0$ of exact period $l$, giving infinitely many distinct parameters. The
implication (ii)$\Rightarrow$(i) is Lemma~\ref{lem:algebraic}(b).

For (i)$\Rightarrow$(iii), let $V$ carry a generic small sequence. A constant
coordinate has height zero, hence lies in the standard set. Remove the constant
coordinates and keep one parameter coordinate in each class of coordinates linked by
an equation $x_i=\xi x_j$ on $V$. The removed coordinates are determined by the
others, so the image is closed, irreducible and carries a generic small sequence.
Suppose that it is proper, and take a minimal algebraically dependent set $S$ of the
remaining coordinates. It has at least two elements, since no remaining coordinate is
constant. By part~(1) it is not of mixed type. If it contains a parameter coordinate,
Propositions~\ref{prop:three} and~\ref{prop:two} give $|S|=2$ and a relation
$x_j=\xi x_i$ between two retained coordinates, contrary to the choice. If it
consists of dynamical coordinates, let $V_S$ be the closure of the image of $V$ in
$\AG^S$, an irreducible hypersurface carrying a generic small sequence. Ghioca,
Nguyen and Ye~\cite[Theorem 1.1(2)]{GNY2} show that $V_S$ is an irreducible
component of an intersection of preimages $\pi_{ij}^{-1}(C_{ij})$, with
$C_{ij}\subset\PP^1\times\PP^1$ curves preperiodic under
$(g_i^{u},g_j^{v})$ and $\deg g_i^u=\deg g_j^v$. Since $V_S$ is a hypersurface it
equals one such preimage. No coordinate of $S$ is constant on $V_S$, so $C_{ij}$
projects onto both factors. Every coordinate of $S$ occurs in a defining equation,
so $|S|=2$. This is a preperiodic curve for two distinct factors, which
unrelatedness excludes. Hence the image is the whole space, and $V$ is the special
flat defined by its constants of height zero and its rotations.
\end{proof}

\begin{remark}\label{rem:FG}
For a curve with one coordinate of each kind, Proposition~\ref{prop:two} also
follows from Favre and Gauthier~\cite[Theorem 40]{FG}, after marking $0$ for
$z^d+x$ and $y$ for $g$ translated to be centered. Both pairs are active and
nonintegrable. Item (4) of that theorem is the small sequence, and it implies
item (7), with the positive degrees of Theorem B(3) there. The multiplier of the
fixed point $\alpha$ of $z^d+x$ is nonconstant and compares, through the
semiconjugacies, with a constant multiplier of $g$, a contradiction. For
dependences of any length one can adapt the specialization argument of Mavraki,
Schmidt and Wilms~\cite[Lemmas 3.2--3.4 and Proposition 3.5]{MSW}, which is written
for canonical heights of fixed maps, to the parameter height. Our proof by a local
argument on the boundary of the Multibrot set avoids both.
\end{remark}

\section{Effective bounds for joint orbits}\label{sec:effective}

The sparse and relative-height theorems need to move a tuple of small
height into a prescribed box by a Galois conjugation, and the Zilber--Pink
theorem needs to cut a variety by an integer polynomial that is small on the
connectedness locus. In both cases one needs the constants to be computable.
Corollary~\ref{cor:joint} supplies them only as limits. This section replaces
the limits by a search that terminates. Only the existence of the constants
and the termination of the search are used later. The reader may skip the
details of the search on first reading.

A rational open box in $\C^v$ is a product of open intervals with rational
endpoints in the $2v$ real coordinates. Write $\Orb_\Q(x)$ for the set of
distinct simultaneous conjugates of $x$ over $\Q$.

\begin{theorem}\label{thm:box}
Given a rational open box $W\subset\C^v$ meeting $S_d^v$, one can compute
positive rationals $\eps_W,\rho_W$ and an integer $A_W\ge1$ such that for
every separated algebraic tuple $x$ we have
\begin{equation}\label{eq:box}
 \min_i[\Q(x_i):\Q]>A_W,\quad \sum_i\kk(x_i)\le\eps_W
 \quad\Longrightarrow\quad
 \frac{\#(\Orb_\Q(x)\cap W)}{\#\Orb_\Q(x)}\ge\rho_W.
\end{equation}
For any nonzero $P\in\Z[X_1,\ldots,X_v]$, one can also compute $A_P$ and
$\eps_P>0$ such that $P(x)=0$ and $\sum_i\kk(x_i)\le\eps_P$ imply
$\min_i[\Q(x_i):\Q]\le A_P$ for separated tuples.
\end{theorem}

The algorithm searches for integer polynomials satisfying strict bounds on
compact sets. We first show why such polynomials exist on a possibly singular
variety. The crucial point is that we can use the same denominator for all
powers of a small section.

\begin{lemma}\label{lem:den}
Let $V\subset\AG^v_\Q$ be irreducible and reduced over $\Q$. Write
$\Z[x]=\Z[x_1,\ldots,x_v]$ and $\mathcal A=\Z[x]/(I(V)\cap\Z[x])$. Suppose
$0\ne s\in\mathcal A\otimes\Q$ and
\begin{equation}
 |s(x)|_p\le1\quad\text{for every prime }p\text{ and }
 x\in V(\overline{\Q}_p)\text{ with }\max_i|x_i|_p\le1.\label{eq:integrality}
\end{equation}
Then $s$ is integral over $\mathcal A$. In particular, if $\sup_T|s|<1$ on a
compact subset $T$ of $V(\C)$, there is an integer polynomial nonzero on the
generic point of $V$ whose absolute value is strictly below one on $T$.
\end{lemma}

\begin{proof}
Put $u=1/s$ and $\mathcal B=\mathcal A[u]$ in the fraction field of $\mathcal A$.
Integrality of $s$ is equivalent to $1\in u\mathcal B$, by dividing a monic
equation by its leading power and conversely. Suppose a maximal ideal
$\mathcal M$ of $\mathcal B$ contains $u$. It contains a positive integer
clearing the denominator of $s$, since $a=u(as)$ for a denominator $a$. Hence
its residue characteristic is a prime $p$ and its residue field is finite by the
field form of the Nullstellensatz.

There is a prime $\mathcal Q\subset\mathcal M$ avoiding $pu$ such that
$\mathcal M/\mathcal Q$ has height one. Indeed, work in the local domain
$\mathcal B_{\mathcal M}$. While its dimension is at least two, choose an
element of its maximal ideal outside the finitely many height-one primes
containing $pu$, by prime avoidance. Such primes are minimal over $(pu)$. The
chosen element is nonzero. Quotient by a minimal prime over this element, of
height one by the principal ideal theorem~\cite[Tag 00KD]{Stacks}. The image
of $pu$ is still nonzero and still in the maximal ideal. The dimension
strictly decreases and stays positive. Contract the resulting prime to
$\mathcal B$.

The dimension formula for finite type domains over $\Z$~\cite[Tags 00NH
and 02II]{Stacks} gives
\[
 1=\operatorname{ht}(\mathcal M/\mathcal Q)
  =1+\operatorname{trdeg}_{\Q}\operatorname{Frac}(\mathcal B/\mathcal Q).
\]
Here the residue field has transcendence degree zero over $\mathbb F_p$, and
$\Z$ is universally catenary. Thus the fraction field is a number field $E$.
Adjoin its ring of integers to $\mathcal B/\mathcal Q$ inside $E$ and take a
prime above $\mathcal M/\mathcal Q$ by integrality. The local ring there
contains the corresponding localization of $\mathcal O_E$. It equals this
discrete valuation ring since any strictly larger subring of $E$ would invert
$p$. We have obtained a point over $\overline\Q_p$ with integral coordinates
and $0<|u|_p<1$, contradicting \eqref{eq:integrality}. In this specialization
the equation $u(as)=a$ still holds in characteristic zero.

Finally $\mathcal A[s]$ is generated as an $\mathcal A$-module by finitely
many powers of $s$. A single positive integer $D_0$ clears their denominators.
For every $j$, $D_0s^j\in\mathcal A$. For large $j$ this element is nonzero
and has norm at most $D_0(\sup_T|s|)^j<1$. Take any integral polynomial
representative. This argument uses no regularity, geometric irreducibility,
resolution or normalization algorithm. It only proves existence. The search
below enumerates the final polynomials.
\end{proof}

\subsection{A strict inequality on a subvariety}
On $X=(\PP^1_\Q)^v$ take $L=\mathcal O(1,\ldots,1)$ with the sum of the
metrics~\eqref{eq:metric}. The affine weights are $\sum_i G_{w}(x_i)$, with
$G_w$ the weight of Section~\ref{sec:small} at the place $w$. The height of a
finite tuple is $d\sum_i\kk(x_i)$. The metric admits the positive
approximations required in~\cite[(1.2)--(1.3)]{Zhang}, also after restriction
to any integral projective subvariety. Indeed put $d_n=d^{n-1}$ and take in
one factor the smooth weights
\[
       \frac{\log(1+|P_n(c)|^2)+\log(1+|c|^2)}{2(d_n+1)} .
\]
Before division by $d_n+1$ these come from the pullback along $P_n$ and one
additional Fubini--Study metric. The models at finite places are the standard
ones since $P_n$ is monic integral. On the projective closure inside
$(\PP^1_\Z)^v$ the exterior tensor products restrict to relatively ample
bundles. The complex metrics extend with positive curvature to the ambient
manifold. The difference $\log^+|P_{n+1}|-d\log^+|P_n|$ is uniformly bounded.
For $|c|\le3$ use the two triangle inequalities. For $|c|>3$ use $|P_n|\ge|c|$
and $|c/P_n^d|\le1/3$. Telescoping proves uniform convergence after
subtracting the standard weight, including at infinity.

First consider a proper affine subvariety $V$ irreducible over $\Q$. If a
geometric component lies on $x_i^{d-1}=x_j^{d-1}$ with $i\ne j$, so do all
conjugates. If one has a constant coordinate, the same coordinate satisfies one
nonzero univariate rational polynomial on all of $V$, by conjugacy. In either
case we have a terminal test. In the remaining case $v\ge2$, all coordinates
are nonconstant and no geometric component is defined by equations of
type~\eqref{eq:special}.

On the projective closure $\overline V$ the essential minimum of the above
height is strictly positive. Here heights and minima are taken on a geometric
component $V_0$ of $\overline V$, defined over a number field and with the
conjugate components forming one Galois orbit. Otherwise for every $n$ the
points of height $<1/n$ in its affine part are dense in $V_0$, since the sets
are Galois invariant and the boundary of their closure is a proper closed
subset. Enumerate the proper closed subsets of $V_0$ defined over $\Qbar$ and
avoid the first $n$ at step $n$. This sequence is generic also over $\C$ by
the expansion argument of Lemma~\ref{lem:algebraic}. It contradicts
Theorem~\ref{thm:class} on the affine component.

Write $m=1+\dim V$. By Zhang~\cite[(1.10)]{Zhang},
\[
 h_{\overline L}(\overline V)\ \ge\ \frac{e_1+\cdots+e_m}{m}>0 ,
\]
since the other minima are nonnegative. Zhang (1.7) and the Minkowski step at
the beginning of the proof of (1.8) give a nonzero rational section of some
power on $\overline V$, of sup norm at most one at every finite place and
strictly below one at infinity. Indeed the positive leading term of the adelic
Euler characteristic has order $n^m$, whereas the dimension has order $n^{m-1}$.
One needs only a single section. No positivity on every smaller subvariety is
assumed. Section 1 of~\cite{Zhang} works on an irreducible projective variety
over $\Q$ with no smoothness assumption. We work with the whole variety over
$\Q$.

Restrict the section to the affine frame. It is regular there, hence an element
of $\mathcal A\otimes\Q$ as in Lemma~\ref{lem:den}. At every integral
algebraic $p$-adic point the frame has norm one. On $V(\C)\cap M_d^v$ it also
has norm one. By Lemma~\ref{lem:den} there is a polynomial
$R_0\in\Z[x_1,\ldots,x_v]$ nonzero on the generic point of $V$ with
\begin{equation}
       |R_0|<1\quad\text{on }V(\C)\cap M_d^v .\label{eq:strict}
\end{equation}

\subsection{A strict inequality outside a box}
On the full product the height of $X$ is zero by the dense PCF grid and the
inequalities for the successive minima. The normalized curvature measure at
infinity is $\omega_d^{\otimes v}$ by Lemma~\ref{lem:supports}. Put
$U=W\cup\overline W$, where the bar means coordinatewise conjugation. Choose a
nonnegative smooth real function $f$ supported in $U$, invariant under
conjugation and positive at a point of $S_d^v$. Its mean $\mu$ under the
normalized measure is positive. For the metric with norms at infinity
multiplied by $\exp(-\epsilon f)$, the height of $X$ is
$h_{\overline L}(X)+\epsilon\mu+O(\epsilon^2)$. By Yuan~\cite[Lemma 3.3 and
pp.~36--38]{Yuan}, the adelic Euler characteristic in degree $N$ divided by
$N\dim H^0(X,NL)$ has lower limit at least this perturbed height minus
$O(\epsilon^2)$. Here $X$ is projective over $\Q$, the initial metric is
semipositive, the algebraic bundle is ample, and the variation is smooth.
Choose $\epsilon>0$ sufficiently small. Minkowski's theorem again gives a
nonzero section of a power with finite norms at most one and perturbed
archimedean norm strictly below one. Outside $U$ the perturbation vanishes. In
the affine frame the section has modulus strictly below one on
$M_d^v\setminus U$. Its coefficients are integral by the finite Gauss norms, or
use Lemma~\ref{lem:den} on affine space.

\subsection{The finite search}
For $l\ge1$ and $\delta\ge0$ put
\[
 M_{l,\delta}=\{c:\ |P_j(c)|\le2+\delta,\quad 1\le j\le l\}.
\]
The sets $M_{l,0}$ decrease to $M_d$ by escape once an iterate exceeds two in
modulus. For any strict inequality just obtained we may take a power, then
enlarge $M_d$ to $M_{l,\delta}$ for some $l$ and rational $\delta>0$,
retaining a bound of $1/2$. This follows by nested compactness, first in $l$
and then as $\delta$ decreases to zero. In particular we can search for a
nonzero integer polynomial $R_W$ satisfying
\begin{equation}\label{eq:outside}
                 |R_W|\le1/2\quad\text{on }M_{l,\delta}^v\setminus U.
\end{equation}

For an input polynomial $P$, or for this $R_W$, enumerate finite rooted trees.
Label each vertex by finitely many integer equations for a closed affine set
$Y$, starting with the zero set of the polynomial. A terminal vertex must
satisfy one of the following tests.
\begin{enumerate}
\item $Y$ is empty.
\item $Y$ lies on $x_i^{d-1}=x_j^{d-1}$ for some $i\ne j$.
\item A specified nonconstant univariate integer polynomial in one coordinate
vanishes on $Y$. Record its degree.
\end{enumerate}
At an internal vertex give an integer polynomial $R$, a positive integer $l$,
a positive rational $\delta$, and child sets covering $Y\cap\{R=0\}$. Require
\[
               |R|\le1/2\quad\text{on }Y(\C)\cap M_{l,\delta}^v.
\]
Allow $R=0$ to decompose a reducible set. All tests, including the covering
and~\eqref{eq:outside}, are decidable by quantifier elimination over real
closed fields in real and imaginary parts. Enumerate finite descriptions in
increasing length, breaking ties lexicographically. A successful tree exists
by rational irreducible decomposition and~\eqref{eq:strict}, since each cut on
a nonterminal component lowers dimension. No test of dimension decrease on the
submitted tree is needed.

\subsection{The error for positive critical height}
At an archimedean place, if $|P_j|>2$ then $|P_j|\ge|c|$ and
$|P_{n+1}|\ge|P_n|^d/2>|P_n|$ for $n\ge j$. Thus
\[
 G_\infty(c)\ge d^{1-j}\left(\log|P_j(c)|-\frac{\log2}{d-1}\right),
 \qquad c\notin M_{l,\delta}\ \Longrightarrow\
 G_\infty(c)\ge r_{l,\delta}:=d^{1-l}\frac{\delta}{2+\delta}.
\]
In particular $\log^+|c|\le\log2+G_\infty(c)$ and
\begin{equation}\label{eq:heightbound}
                    h(c)\le\log2+d\kk(c).
\end{equation}

Let $R$ be any nonzero cutting polynomial, or $R_W$ from~\eqref{eq:outside}.
Take $U=\varnothing$ at a cutting vertex. Choose $2^p$, $p\ge0$, bounding the
sum of the absolute coefficients of $R$. Put
\[
         L_R=p+\deg R+1,\qquad C_R=\deg R+L_R/r_{l,\delta}.
\]
For $x\in Y(\C)$, using $Y=\AG^v$ in the box case, we have
\[
 \log|R(x)|\le-\log2+L_R(\log2)\mathbf 1_U(x)
                              +C_R\sum_iG_\infty(x_i).
\]
Indeed inside $M_{l,\delta}^v\setminus U$ use the strict bound. Elsewhere use
the coefficient bound and $\log^+|x_i|\le\log2+G_\infty(x_i)$. Outside
$M_{l,\delta}^v$ the extra term $L_R\sum_iG_\infty(x_i)/r_{l,\delta}$ is at
least $L_R$. At a finite place the upper bound is $\deg R\sum_iG_w(x_i)$. If
$R(x)\ne0$ the product formula now gives
\begin{equation}\label{eq:prod}
             0\le-\log2+L_R(\log2)\rho_U
                              +d C_R\sum_i\kk(x_i),
\end{equation}
where $\rho_U$ is the fraction of the absolute orbit in $U$. Every
simultaneous conjugate lies on the rational variety at that vertex.

Take the minimum of $1$ and all $1/(4dC_R)$ as the threshold and the maximum
of $1$ and the recorded degrees as the degree bound. At a cutting vertex
\eqref{eq:prod} would give $\log2\le1/4$. The tuple therefore lies on a child
set. A separated tuple on the original zero set reaches a univariate terminal,
proving the polynomial assertion of Theorem~\ref{thm:box}. At larger minimum
degree $R_W(x)\ne0$. Applying~\eqref{eq:prod} to $R_W$ gives
$\rho_U>1/(2L_{R_W})$ since $\log2>1/2$. Invariance under complex conjugation
gives~\eqref{eq:box} with $\rho_W=1/(4L_{R_W})$. This proves the theorem.

The tests certify the orbit estimate even if one does not know whether the box
meets $S_d^v$. That intersection was used only to ensure termination. Thus one
may enumerate boxes together with the finite data proving the estimate.

\section{Sparse identities}\label{sec:sparse}

We now eliminate the coefficients of~\eqref{eq:sum} by choosing several
simultaneous conjugates of part of the tuple. The result is a determinant
whose entries are products of powers of linear forms. We must show that this
determinant does not vanish, uniformly in all the exponents. This uniformity
is the main difficulty. For a fixed finite set of exponent arrays one could
enumerate the finitely many cases. Here the exponents are arbitrary integers.
The sizes of the terms in the Laplace expansion depend on the exponents only
through the signs of finitely many logarithmic sums, and the sign pattern
depends on the direction of the exponent vector. These directions form a
compact set, and Lemma~\ref{lem:avoid} gives finitely many boxes that decide the
sign for all of them. When two exponent vectors are close, we merge their
columns and recurse, and the recursion terminates because the number of classes
drops.

\subsection{Linear factors on a row}
Let $\Phi$ be a separated list of $u\ge0$ nonzero algebraic constants. Use
$h\ge0$ shared variables $Y$ and $w\ge1$ variables $Z$ in each row. After
absorbing into the coefficient all differences involving no row variable, the
factors are, up to scalars,
\begin{equation}\label{eq:rowforms}
     Z_i,\qquad Z_i-\xi Z_j\ (i<j),\qquad Z_i-\xi Y_j,\qquad
       Z_i-\xi\varphi\quad (\varphi\in\Phi,\ \xi\in G).
\end{equation}
The unary factor includes a difference with zero or within the same orbit.
Write $\ell_e$, $e\in\mathcal F$, for the whole list~\eqref{eq:rowforms}.
These forms are pairwise nonproportional. Forms from different rows also
cannot be proportional since each uses a variable unique to its row. For
$p\in\Z^{\mathcal F}$ put $M_p(Z,Y)=\prod_e\ell_e(Z,Y)^{p_e}$. Use $Z_i$
henceforth for an entire row of $w$ variables.

\begin{proposition}\label{prop:det}
For each $\varsigma,w\ge1$, $h\ge0$ and $\Phi$ as above, one can compute an
integer $A_\Delta(\varsigma,w,h,\Phi)\ge1$ and a positive rational
$\eps_\Delta$ such that every formally nonzero determinant
\begin{equation}\label{eq:det}
              \Delta=\det\big(M_{a_j}(Z_i,Y)\big)_{i,j=1}^\varsigma,
                        \qquad a_j\in\Z^{\mathcal F},
\end{equation}
stays nonzero when the $\varsigma w+h$ arguments are specialized to nonzero
algebraic numbers of minimum absolute degree greater than $A_\Delta$ and sum
of critical heights at most $\eps_\Delta$, provided that the arguments and
$\Phi$ together are separated.
\end{proposition}

The proof has three steps. The first expands the determinant over classes of
columns. The second shows that one term dominates when the class exponents are
far apart. The third merges classes that are close.

\subsubsection*{Step 1: expansion over classes}
Partition the columns into classes $C_\alpha$ and choose a representative column
in each. Fix integral offsets $q_j$, zero at the representatives. Consider the
arrays $a_j=p_\alpha+q_j$ for $j\in C_\alpha$, with $p_\alpha$ still arbitrary.
Initially all classes are singletons. For assignments $\pi$ of rows to classes
with $\#\pi^{-1}(\alpha)=\#C_\alpha$, Laplace expansion gives
\begin{equation}\label{eq:expansion}
\begin{aligned}
 \Delta&=\sum_\pi D_\pi T_\pi,\qquad
 T_\pi=\prod_i M_{p_{\pi(i)}}(Z_i,Y),\\
 D_\pi&=\pm\prod_\alpha
  \det\big(M_{q_j}(Z_i,Y)\big)_{\pi(i)=\alpha,\ j\in C_\alpha}.
\end{aligned}
\end{equation}
The signs depend only on the assignment and the orders of the indices. The
factor $D_\pi$ is a minor of fixed exponents, and $T_\pi$ is the part that
depends on the class exponents $p_\alpha$. Discard the identically zero
$D_\pi$ by exact computation over $\Q(G,\Phi)$. Let $m$ be the number retained.
If $m=0$ the determinant is identically zero for all arrays under consideration
and we can use both bounds equal to one.

\subsubsection*{Step 2: dominance}
For each unordered pair of different retained assignments choose an ordering
$(\pi,\nu)$. Use an independent direction $t_{\pi\nu}$ on the boundary of
$[-1,1]^{\varsigma\#\mathcal F}$ for every pair. The product $\mathcal K$ of
these boundaries is compact, with the empty product a singleton. We seek a
finite cover of $\mathcal K$ by rational open rectangles. For each rectangle
choose a rational box $W\subset\C^{\varsigma w+h}$ and rationals
$0<c_W<C_W$, $s_W>1$. Use every embedding of $\Q(G,\Phi)$. On the two closures
require the arguments to be nonzero and separated together with the embedded
constants, $c_W<|D_\pi|<C_W$ for all retained assignments, and
\begin{equation}\label{eq:dir}
 \left|\sum_{i,e} t_{\pi\nu;i,e}\log|\ell_e(Z_i,Y)|\right|>\log s_W
\end{equation}
for each pair. Fix one sign for the sum on the rectangle and box for each pair
and each embedding. Require also the finite data of
Section~\ref{sec:effective} giving~\eqref{eq:box} for $W$.

These conditions can be checked. For the chosen sign use linearity in the
direction and test the rational vertices of the full closed rectangle,
including vertices away from $\mathcal K$. Clearing powers and squaring gives
real algebraic inequalities. All the remaining tests, including coverage, are
decidable by real quantifier elimination. To see that a finite cover exists,
fix a point of $\mathcal K$. We apply Lemma~\ref{lem:avoid} simultaneously to the
following tests. First, the embedded logarithmic expressions~\eqref{eq:dir},
normalized as in the lemma by collecting repeated forms and keeping the added
constants. Within any single test the forms are nonproportional and the
direction has maximum norm one, so the test still has a nonzero coefficient.
Second, the numerators and denominators of the nonzero minors. Third, the
\emph{exclusion polynomials}, which are the polynomials
$z_i^{d-1}-z_j^{d-1}$ and $z_i^{d-1}$ in the arguments and
$z_i^{d-1}-\varphi^{d-1}$ for $\varphi\in\Phi$, taken for every embedding of
the constants. The lemma gives an argument in $S_d^{\varsigma w+h}$ at which all
tests are nonzero, and they stay bounded away from zero on a compact
neighborhood. In particular the exclusion polynomials stay bounded away from
zero on this neighborhood. Hence the arguments remain nonzero and separated,
together with the embedded constants, on the closure of a small box, and all
the bounds hold strictly for suitable constants. By continuity choose the
rectangle and a box containing this argument with the stated bounds on their
closures. This box admits the extra orbit data. Compactness gives a finite
cover. Enumerate the full records together so that no separate search has to
terminate for a box disjoint from the support.

Take $A_*=\max_WA_W$ and choose $J\ge1$ with $s_W^J>1+mC_W/c_W$ for every box.
Suppose all different class representatives have maximum-norm distances at
least $J$ in their exponent vectors. Then
\[
 v_{\pi\nu}=(p_{\pi(i)}-p_{\nu(i)})_i,\qquad
                      \|v_{\pi\nu}\|_\infty\ge J .
\]
Use the directions $v_{\pi\nu}/\|v_{\pi\nu}\|_\infty$ and a covering rectangle.
On its box, for every embedding, the ratio of the larger to the smaller
modulus of $T_\pi,T_\nu$ exceeds $1+mC_W/c_W$ by~\eqref{eq:dir}. The summand
with largest $|T_\pi|$ in~\eqref{eq:expansion} therefore dominates the sum of
the moduli of the others. For $m=1$ the minor bound suffices. With minimum
degree greater than $A_*$ and sum of critical heights at most
$\min_W\eps_W$, an absolute conjugate reaches this box. The automorphism
sending the arguments there also sends the coefficients to one of the tested
embeddings. A zero of $\Delta$ would remain zero, a contradiction.

\subsubsection*{Step 3: merging}
Otherwise merge a pair of classes $\alpha,\beta$ with distance $<J$. Retain the
representative of $\alpha$, add $p_\beta-p_\alpha$ to every offset of $\beta$,
and leave all other offsets unchanged. Include as children all such pairs and
all integer vectors of norm $<J$ for the added difference. Retain the maximum of
$A_*$ and the degree thresholds of all children, and the minimum of all the
corresponding critical height thresholds. For one class the child list is
empty. The number of classes decreases, so the recursion terminates and at the
initial state the two bounds work for all arrays. This proves
Proposition~\ref{prop:det}.

\subsection{The two degree bounds}
For $a\ge1$ let $\mathcal L_a$ consist of the roots of integer polynomials of
degree $1\le j\le a$ with coefficient of $X^{j-i}$ bounded in modulus by
$\binom ji4^j$, including $i=0$. If $\kk(c)\le1/(2d)$ then $h(c)<\log4$
by~\eqref{eq:heightbound} and $\log2>1/2$. Thus $\mathcal L_a$ contains every
such $c$ of absolute degree at most $a$, by expanding the primitive minimal
polynomial and using its Mahler measure $\exp(jh(c))$.

Use Proposition~\ref{prop:det} in the range
\[
                 u+h+w\le k,\qquad w\ge1,\quad 1\le\varsigma\le r.
\]
A single row variable with $u=h=0$ is allowed. Put $a_0=1$, and for
$0\le j\le k$ let $a_{j+1}$ be one plus the maximum of $a_j$ and all such
$A_\Delta$ with $\Phi$ a separated nonzero tuple from $\mathcal L_{a_j}$ in the
stated range of dimensions, including the empty tuple. Set
\begin{equation}
       t_0^*=a_{k+1},\qquad
       t_{i+1}^*=(d-1)rk^2(t_i^*)^k\quad(0\le i\le k),\qquad
       D(d,k,r)=t_{k+1}^* .                                     \label{eq:D}
\end{equation}
Take $\eps(d,k,r)$ to be the minimum of $1/(2d)$ and all $\eps_W/(rk)$
encountered in these searches.

\begin{proof}[Proof of Theorem~\ref{thm:sparse}]
Every formal identity specializes since all differences at the tuple are
nonzero. Conversely, suppose~\eqref{eq:sum} holds but the substituted rational
function is nonzero. Choose one of the $k+1$ intervals $(t_i^*,t_{i+1}^*]$
containing none of the at most $k$ relative degrees of the representatives over
$\Kg$. Fix only the representatives with degrees at most $t_i^*$.
Specialization shows that the expression is still formally nonzero, and at
least one free representative remains. Adjoining the fixed ones to $\Kg$ costs
at most $(t_i^*)^k$ in degree. Thus each remaining degree over that enlarged
field exceeds $(d-1)rk^2$, and each free absolute degree exceeds $a_{k+1}$.
Split the fixed entries again using an interval $(a_j,a_{j+1}]$ without any of
their absolute degrees. Those at most $a_j$ form the list $\Phi$. The others are
the shared arguments of degrees above $a_{j+1}$.

Let $E$ be the enlarged field and write $Y_0$ for the shared representatives
and $Z_0$ for the $w$ free ones. Using~\eqref{eq:rowforms}, absorb all scalars
into the coefficients in $E$. Choose from the resulting functions of $Z$ a
basis of their $E$-linear span, with $Y=Y_0$. Let its size be $\varsigma\le r$.
The expression in this basis has a nonzero coefficient vector and vanishes at
$Z_0$.

Choose $\varsigma$ simultaneous conjugates of $Z_0$ over $E$ with all entries
in different rotation orbits. Indeed in a finite normal extension of $E$
containing all entries a uniform automorphism distributes each entry uniformly
on its orbit. With $i-1$ rows chosen, the fraction meeting a previous rotation
orbit is bounded by
\[
     \frac{(d-1)(i-1)w^2}{\min_{t_j\text{ free}}[E(t_j):E]}<1 .
\]
There are no internal coincidences up to rotation, nor can a row meet rotations
of $\Phi,Y_0$, since these and $G$ are fixed. Every row satisfies the same
numerical linear relation. Consequently the basis determinant~\eqref{eq:det}
vanishes at these rows and $Y_0$.

On independent rows it is formally nonzero even with $Y=Y_0$. Otherwise their
evaluation vectors on $E^w$ off the factor hyperplanes could not span
$E^\varsigma$. A nonzero linear functional annihilating all those vectors gives
a rational dependence on a dense open set over the infinite field $E$, contrary
to basis independence. Making $Y$ indeterminate also gives a nonzero
determinant. Its $\varsigma w+h\le rk$ arguments have minimum absolute degree
exceeding the chosen $A_\Delta$ and total critical height below or equal to the
required threshold. This contradicts Proposition~\ref{prop:det}.
\end{proof}

\subsection{Multiplicative relations and fields}
For a group $\Gamma\subset\Qbar^\times$ write $\sqrt\Gamma$ for the set of
algebraic numbers some positive power of which belongs to $\Gamma$. Put
$\mathcal A(m)=\bigcup_{e:n_e\ne0}\supp e$ in~\eqref{eq:collected}.

\begin{corollary}\label{cor:index}
Under the assumptions of Theorem~\ref{thm:sparse} with $r=2$, put $U=U_m(c)$
and $D=D(d,k,2)$. If $U\in\sqrt{\Kg^\times}$, then $[\Kg(t_i):\Kg]\le D$ for all
$i\in\mathcal A(m)$. Moreover for every nonzero integer $N$,
\begin{equation}\label{eq:index}
                 [\Kg(t_i:i\in\mathcal A(m)):\Kg(U^N)]\le D^{\#\mathcal A(m)}.
\end{equation}
\end{corollary}

\begin{proof}
Take $a=U^N\in\Kg^\times$ for some $N\ge1$ and apply Theorem~\ref{thm:sparse}
over $\Kg$ to $U_{Nm}-a$. After fixing the representatives of bounded degree,
the factors with a free variable remain nonconstant and pairwise
nonproportional by the list~\eqref{eq:rowforms}. Unique factorization gives
$Nn_e=0$ for every such factor. This proves the first assertion. For arbitrary
$N\ne0$, apply it with base field $\Kg(U^N)$, which is contained in
$\Kg(t_i:i\in\mathcal A(m))$ by~\eqref{eq:collected}. Multiplying the individual
degree bounds proves~\eqref{eq:index}.
\end{proof}

\begin{corollary}\label{cor:finite}
For fixed $d,k$ and a subgroup $\Gamma\subset\Qbar^\times$ with elements
$\gamma_1,\ldots,\gamma_t$ such that every element of $\Gamma$ has a positive power
in the group they generate, there is a finite set of PCF parameters such that for every tuple of distinct PCF
parameters
\[
       U_m(c)\in\sqrt\Gamma\quad\Longrightarrow\quad
       t_i\text{ belongs to this set for every }i\in\mathcal A(m).
\]
The set can be computed from $d$, $k$ and $\gamma_1,\ldots,\gamma_t$.
\end{corollary}

\begin{proof}
Put $K=\Q(\gamma_1,\ldots,\gamma_t)$. A positive power of each element of $\Gamma$
lies in the group generated by the $\gamma_i$, hence in $K^\times$. So
$\sqrt\Gamma\subseteq\sqrt{K^\times}$. Corollary~\ref{cor:index} bounds each
indicated absolute degree by $[\Kg:\Q]D$. There are only finitely many PCF
parameters of bounded degree, and one can list them, since a PCF parameter is
an algebraic integer all of whose conjugates have modulus at most $2$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:quad}]
Let $d=2$, so that $G$ is trivial and each nonzero parameter is its own
representative. The forms $X_i$ and $X_i-X_j$ are the factors of~\eqref{eq:collected},
one for each unordered pair of entries of the tuple and one for each entry and
zero. Take $E$ from Corollary~\ref{cor:finite}, enlarged by $0$. Suppose that
$U_m(c)$ has a positive power in $\Gamma$ and that $m_{ij}=0$ whenever both
$c_i$ and $c_j$ lie in $E$. For a pair with $m_{ij}\ne0$ and an endpoint
$c_i\notin E$ the corresponding form has $n_e=m_{ij}\ne0$ and support containing
$i$. Corollary~\ref{cor:finite} puts $c_i$ in $E$, a contradiction. So all
exponents vanish.
\end{proof}

For $\Gamma=\{1\}$ this says that the differences with at least one endpoint
outside $E$ are multiplicatively independent modulo torsion. For higher degree
Corollary~\ref{cor:finite} forces the collected exponent of each factor meeting
a representative outside the finite set to vanish. The rotation triple in the
introduction shows why collection is necessary.

Write $C_j$ for the set of centers of period $j$. For the quadratic family
Poonen's identity~\cite[Lemma 27]{BEK} gives, for $p,q>1$ distinct,
\begin{equation}\label{eq:resultant}
                  \prod_{c\in C_p}\prod_{c'\in C_q}(c-c')=\pm1 .
\end{equation}
Indeed for $c\ne0$ the change of variable $z=cw$ gives $cw^2+1$. The monic
exact-period polynomials in~\cite[Section 3]{BEK} thus have root sets $C_j$ for
$j>1$, with simple roots. All factors are algebraic integers and consequently
are units. For general PCF parameters this may fail, as $-2$ and $0$ show in
degree two.

\subsection{Necessity of the bounds}\label{sec:necessity}
Identity~\eqref{eq:resultant} shows why the number of parameters in
Theorem~\ref{thm:sparse} must be bounded. Let $p$ and $q$ tend to infinity
through distinct primes. Both sets of centers are nonempty by the proof of
Theorem~\ref{thm:mixed}. For any fixed degree bound, all the centers eventually
exceed it in absolute degree. Indeed there are only finitely many PCF
parameters of bounded degree and each center has a single exact period. Square
\eqref{eq:resultant} and subtract $1$. This gives a two-term relation over $\Q$
which is not an identity in the free variables. Every factor in the product
gives a distinct linear divisor. Hence no bound independent of $k$ can work.

To see why the number of terms must be bounded, keep $k=2$, take $K=\Q$ and
choose a center $c$ of degree larger than any proposed bound $D\ge1$. Its
minimal polynomial gives a relation in powers of the difference $c-0$. Fixing
zero leaves a nonzero polynomial in the other variable. Finally, if we replace
$\Q$ by $K=\Q(c)$ the two-term relation $(c-0)-c=0$ uses $c$ as a coefficient
in its second term. This rules out replacing relative degree by absolute degree
for arbitrary coefficient fields.

\section{Relative heights and totally real fields}\label{sec:heights}

\subsection{An absolute lower bound}
We first keep the entries of small absolute degree fixed. In this step all
factors supported on them are excluded. A quotient of two conjugates will then
remove this restriction.

\begin{lemma}\label{lem:abs}
Consider first a separated tuple $z$ of $v\ge1$ nonzero entries. For a product
$V_l(z)$ of the normalized factors of~\eqref{eq:collected} alone with exponent
vector $l$, we can compute an integer $A_v\ge1$ and positive rationals
$\eps_v,\beta_v$ such that
\begin{equation}
 \left.
 \begin{aligned}
  &\kk(z_i)\le\eps_v \quad(1\le i\le v),\\
  &l_e=0\quad\text{if }\max_{j\in\supp e}[\Q(z_j):\Q]\le A_v
 \end{aligned}
 \right\}
 \quad\Longrightarrow\quad h(V_l(z))\ge\beta_v\|l\|_1 .       \label{eq:abs}
\end{equation}
This includes $v=1$.
\end{lemma}

\begin{proof}
For any $0\le u<v$ fix a separated list $\Phi$ of $u$ nonzero constants. Use
$v-u$ variables and take all the normalized factors with at least one variable.
Order variables before constants. Reordering a factor changes it only by a root
of unity and possibly inverts the label $\xi$. For real exponent directions on
the unit sphere in the sum norm seek a finite cover by rational rectangles with
boxes $W$ and the finite data giving~\eqref{eq:box}. On each pair of closures
require the absolute value of the directional log sum to exceed $\log s_W$ for
a rational $s_W>1$, for every embedding of $\Q(G,\Phi)$, allowing the sign to
depend on that embedding. Require all arguments to be nonzero and separated from
one another and from the embedded constants. Apply Lemma~\ref{lem:avoid} to all
the embedded lists simultaneously, as in Step 2 of the proof of
Proposition~\ref{prop:det}. The sphere is nonempty because it includes the unary
directions. Rational vertex tests and simultaneous enumeration give a
terminating search.

Let $A'(\Phi)$ be the maximum of 1 and all thresholds of the resulting boxes.
Reset $a_0=1$. For $0\le j\le v$ set $a_{j+1}$ equal to one plus the maximum of
$a_j$ and all $A'(\Phi)$ with $u<v$ and $\Phi$ selected as above from
$\mathcal L_{a_j}$. Set
\[
 A_v=a_{v+1},\qquad \eps_v=\min\bigl(\{1/(2d)\}\cup\{\eps_W/v\}\bigr),
 \qquad \beta_v=\tfrac12\min_W \rho_W(1-1/s_W)
\]
using all the boxes in these searches, counted with their records. For $l\ne0$
choose a vacant interval $(a_j,a_{j+1}]$ for the $v$ absolute degrees. The
entries below it form $\Phi$. At least one entry lies above it and no supported
factor is confined to $\Phi$, by the hypothesis of~\eqref{eq:abs}. The
direction $l/\|l\|_1$ on the remaining factors selects a rectangle.
By~\eqref{eq:box} the moving entries reach the corresponding box on at least
the fraction $\rho_W$ of absolute embeddings. Each such embedding gives
absolute log modulus of the product greater than $\|l\|_1\log s_W$,
independently of the embedding on $G,\Phi$. The product formula gives twice the
height at least the average absolute archimedean logarithm. Since
$\log s_W\ge1-1/s_W$, this proves~\eqref{eq:abs}. The zero vector is immediate.
\end{proof}

\subsection{Removing factors of small degree}
\begin{proof}[Proof of Theorem~\ref{thm:height}]
Take $A=\max_{1\le v\le2k}A_v$, $\Lambda(d,k)=(d-1)k^2A^k$,
$\beta(d,k)=\min_{1\le v\le2k}\beta_v$ and
$\eps_0(d,k)=\min_{1\le v\le2k}\eps_v$. Put
\[
        I=\{i:[\Kg(t_i):\Kg]>q\Lambda\},\qquad
        E=\Kg(y^a,t_j:[\Q(t_j):\Q]\le A).
\]
The extension degree over $\Kg$ is at most $qA^k$. Thus each $t_i$ with $i\in I$
has degree over $E$ greater than $(d-1)k^2$. By the same count as in the proof
of Theorem~\ref{thm:sparse}, choose an automorphism $\sigma$ over $E$ sending
each such entry outside all original rotation orbits. Conversely none of those
original entries occurs up to rotation in the image list. Indeed
$\sigma t_j=\xi t_i$ with $i\in I$ implies $j\in I$ by invariance of the
relative degree.

List once each nonzero orbit represented among $t,\sigma t$, taking the
original representative when available. This gives a separated tuple $z$ of
length at most $2k$. Its entries satisfy the same critical height bound. In
$U_m/\sigma U_m$ the scalar in $\Q(G)^*$ cancels exactly. Expressing the
remaining normalized factors in terms of $z$ changes them only by roots of unity
and permutes the rotation labels for each pair bijectively. Within either list
distinct factors remain nonproportional. The quotient is therefore a root of
unity times $V_l(z)$ for a collected array $l$. All factors confined to entries
of absolute degree at most $A$ cancel since these representatives are fixed.
Every factor meeting $I$ survives in both copies with its full absolute
exponent because at least one of its orbit indices is absent in the opposite
list. This proves
\[
   \|l\|_1\ge 2\sum_{e:\,\supp(e)\cap I\ne\varnothing}|n_e|,
   \qquad
   \beta\|l\|_1\le h(U_m/\sigma U_m)\le2h(U_m/y).
\]
The lower bound follows from~\eqref{eq:abs}, since $A$ dominates each $A_v$.
The last inequality uses that $\sigma y/y$ is torsion. These are the required
constants.
\end{proof}

\subsection{Parameters of bounded degree over the totally real field}
\begin{proof}[Proof of Theorem~\ref{thm:real}]
The open set
\[
                       \Omega=\{z:\Im(z^{d-1})>0\}
\]
is invariant under $G$, and is disjoint from its complex conjugate. It meets
$S_d$. Indeed on the fixed-point boundary with $d u^{d-1}=\lambda$ on the unit
circle we have
\[
                    (u-u^d)^{d-1}=(\lambda/d)(1-\lambda/d)^{d-1}.
\]
The imaginary part of this nonconstant polynomial cannot vanish on the whole
circle by the maximum principle and the open mapping theorem. Its coefficients
are real, so positive values occur away from $\lambda=1$, as in
Lemma~\ref{lem:arc}.

For each $1\le w\le s$ search simultaneously for a rational box with closure in
$\Omega^w$ and the finite data proving~\eqref{eq:box} for it. This terminates by
the preceding observation and Theorem~\ref{thm:box}, without testing membership
in $S_d$. Take $A$ the maximum of the thresholds and $\eps$ the minimum of
$1/(2d)$ and the corresponding $\eps_W/w$. Suppose
$[\Qtr(c):\Qtr]\le s$ and $\kk(c)\le\eps$. We claim that $[\Q(c):\Q]\le A$.

Zero already satisfies the bound. Otherwise take the whole list of roots of the
minimal polynomial over $\Qtr$, and retain one entry per rotation orbit. All
roots are absolute conjugates of $c$, of the same degree and critical height.
The retained tuple is separated and has length some $w\le s$. If the absolute
degree were greater than $A$, \eqref{eq:box} would put one simultaneous
absolute conjugate of this tuple in $\Omega^w$. Because embeddings permute $G$,
the whole transformed root set would then belong to $\Omega$. Its polynomial has
real coefficients under every embedding, so the set is stable under
conjugation. This is impossible, proving the claim.

It remains to decide the finite list $\mathcal L_A$. Test the degree over $\Qtr$
by enumerating subsets of the rational conjugates that contain $c$ and have
totally real elementary symmetric functions. Take the least cardinality. Total
reality is decidable by exact real root isolation. This criterion is exact since
the minimal polynomial over $\Qtr$ divides the rational one. For $c$ of absolute
degree $n$ with primitive minimal polynomial of positive leading coefficient
$b\ge2$, the finite contributions to $d\kk(c)$ total $\log b/n$, so
$\kk(c)>1/(2dn)$. For an algebraic integer run the exact critical orbit until
repetition or escape beyond two at some embedding. This terminates since without
escape the integral iterates all have bounded degree and bounded conjugates. If
$|P_j|>2+\delta$ at one embedding for rational $\delta>0$, the escape estimate
of Section~\ref{sec:effective} gives $\kk(c)\ge d^{-j}\delta/(n(2+\delta))$.
Thus the PCF subset is decidable and one can decrease $\eps$ to the minimum of
$\eps$ and the positive lower bounds for the remaining candidates. The strict
inequality in Theorem~\ref{thm:real} now gives precisely the desired list.
\end{proof}

In particular for fields with $[\Kg\Qtr:\Qtr]\le l$ the sum in~\eqref{eq:relative}
includes every factor meeting a representative outside the common list in
Theorem~\ref{thm:real} with $s=lq\Lambda$, provided all critical heights are also
below $\eps'$ for these $d,s$. Indeed
$[\Qtr(t_i):\Qtr]\le[\Kg\Qtr:\Qtr][\Kg(t_i):\Kg]$. This includes fields with
$[K\Qtr:\Qtr]$ bounded, since adjoining $G$ costs at most $d-1$.
\section{Special flats and a recursion}\label{sec:recursion}

This section reduces both theorems to a statement about tuples of
constants. We fix $d$, $a$, $b$, the polynomials $g_k$ and a choice of
sets $\Sigma=(\Sigma_0,\ldots,\Sigma_b)$ as in
Definition~\ref{def:special}. For a coordinate $i$ write $\Sigma(i)$
for $\Sigma_0$ if $i$ is a parameter coordinate and for $\Sigma_k$ if
$i$ is the coordinate $y_k$. When the type of a coordinate does not
matter we write all coordinates as $x_1,\ldots,x_n$. Nothing in this
section uses heights or the unrelatedness hypothesis.

\subsection{Basic hyperplanes}
A \emph{basic hyperplane} is the zero set of a single equation
in~\eqref{eq:constraints}. A special flat containing an irreducible
variety $Z$ is defined by equations that hold identically on $Z$.
Hence $\cl Z$ is the common zero set of all equations
in~\eqref{eq:constraints} that hold on $Z$. In a special flat the
parameter coordinates fall into blocks linked by rotations. A block is
either free, or fixed at constants, or forced to vanish by two
inconsistent rotations. A special flat is therefore an affine space
with one free variable for each free block and each free dynamical
coordinate.

\begin{lemma}\label{lem:basic}
Let $L$ be a basic hyperplane. Deleting one coordinate identifies $L$
with an affine space $\AG^{n-1}$ whose coordinates keep their types.
Under this identification the special flats contained in $L$ are
exactly the special flats of $\AG^{n-1}$, and degrees and defects are
preserved.
\end{lemma}

\begin{proof}
If $L$ is $x_i=\xi x_j$ we delete $x_i$, and otherwise we delete the
coordinate that $L$ fixes. The identification is an affine linear
isomorphism, so it preserves degrees. Substitute the equation of $L$
into another equation in~\eqref{eq:constraints}. The result is a
tautology, an impossibility, or again an equation
in~\eqref{eq:constraints}. For instance on $x_1=\xi x_2$ the equation
$x_1=c$ becomes $x_2=\xi^{-1}c$, and $\xi^{-1}c\in\Sigma_0$ by
$G$-stability. The equation $x_1=\xi'x_2$ becomes $x_2=0$ or a
tautology, and $0\in\Sigma_0$. Conversely every equation on
$\AG^{n-1}$ is one on $\AG^n$. Thus special flats correspond, and so do
special closures and defects.
\end{proof}

\subsection{Degrees}
We use four elementary facts. Let $V\subset\AG^m$ be irreducible and
closed.
\begin{enumerate}
\item[(D1)] For an affine linear map $\varphi$, the closure $W$ of
$\varphi(V)$ has degree at most $\deg V$. Here is an argument from (D3). Let $v=\dim V$ and $w=\dim W$. A general
affine subspace $\Lambda$ of codimension $w$ in the target meets $W$ in exactly
$\deg W$ points, all in $\varphi(V)$ and all with fibers of dimension $v-w$ in
$V$. Hence $V\cap\varphi^{-1}(\Lambda)$ has at least $\deg W$ components of
dimension $v-w$, lying over different points. By (D3), applied $w$ times to the
hyperplanes cutting out $\varphi^{-1}(\Lambda)$, these components have total
degree at most $\deg V$.
\item[(D2)] If $V$ is proper of degree at most $B$, some nonzero
polynomial of degree at most $B$ vanishes on $V$. Choose $\dim V$
coordinates that are algebraically independent on $V$ and one more
coordinate. By (D1) the projection to these coordinates is a
hypersurface of degree at most $B$. Its equation is the required
polynomial.
\item[(D3)] If $L$ is a hyperplane not containing $V$, the components
of $V\cap L$ have total degree at most $\deg V$. This is the Bézout
inequality of Heintz~\cite[Theorem 1]{Heintz}.
\item[(D4)] If $V$ is defined over a number field $K$, the polynomial
in (D2) can be chosen over $K$. Its coefficients solve a system of
linear equations over $K$ that has a nonzero complex solution.
\end{enumerate}

\subsection{The projection test}
The next lemma is the geometric core of the recursion. It turns the
jump in dimension along an optimal subvariety into an equation on its
constant coordinates.

\begin{lemma}\label{lem:projection}
Let $Y\subset\AG^n$ be irreducible and closed of dimension $s$ and
degree at most $B$, contained in no basic hyperplane. Let $Z\subsetneq
Y$ be optimal in $Y$. Suppose that no equation $x_i=\xi x_j$ or
$x_i=0$ between parameter coordinates holds on $Z$. Let $I$ be the
set of coordinates $i$ that are constant on $Z$ with value $c_i$ in
$\Sigma(i)$, and put $m=|I|$. Then $m\ge1$ and $\dim Z\ge s-m+1$.
Moreover there is a list of at most $2^n$ nonzero polynomials in the
variables $x_I$ of degree at most $B$, depending only on $Y$ and $I$,
one of which vanishes at $c=(c_i)_{i\in I}$. The parameter entries of
$c$ are nonzero and lie in distinct $G$-orbits.
\end{lemma}

\begin{proof}
By the description of $\cl Z$ above and the hypotheses, $\cl Z$ is the
flat $x_I=c$. Hence $\delta(Z)=n-m-\dim Z$. Since $Y$ lies in no basic
hyperplane, $\delta(Y)=n-s$. Optimality gives $\delta(Y)>\delta(Z)$,
that is $\dim Z>s-m$. As $\dim Z<s$ we get $m\ge1$.

If $m>s$, the closure of the projection of $Y$ to the coordinates in
$I$ has dimension at most $s<m$. By (D1) and (D2) a nonzero polynomial
of degree at most $B$ vanishes on it, hence at $c$. This is the list.

Let $m\le s$. For every set $J$ of $s-m+1$ coordinates outside $I$ the
projection of $Y$ to $I\cup J$ has dimension at most $s<|I\cup J|$. By
(D1) and (D2) there is a nonzero polynomial $F_J$ of degree at most
$B$ vanishing on it. Expand $F_J=\sum_\alpha c_{J,\alpha}(x_I)x_J^\alpha$
and choose one $\alpha$ with $c_{J,\alpha}\ne0$. The list consists of
these coefficients, one for each $J$. The coordinates generate the
function field of $Z$, and those in $I$ are constant on $Z$. As
$\dim Z\ge s-m+1$, some $J$ consists of coordinates algebraically
independent on $Z$. For this $J$ the restriction
$\sum_\alpha c_{J,\alpha}(c)x_J^\alpha$ of $F_J$ to $Z$ vanishes, so
every $c_{J,\alpha}(c)$ vanishes. The last assertion holds because no
equation $x_i=0$ or $x_i=\xi x_j$ holds on $Z$.
\end{proof}

When $Y$ is defined over a number field, (D4) gives the list over the
same field.

\subsection{Covers and the degree bound}
Lemma~\ref{lem:projection} produces tuples of constants on a
polynomial of bounded degree. We now isolate the property of such
tuples that drives the recursion.

\begin{definition}\label{def:cover}
Let $I$ be a nonempty set of coordinates and $P\in\C[x_I]$. A
\emph{hit} of $P$ is a point $c\in\prod_{i\in I}\Sigma(i)$ with
$P(c)=0$ whose parameter entries are nonzero and lie in distinct
$G$-orbits. We say that $\Sigma$ \emph{admits covers with bound}
$A(B)$ if for every $I$ and every nonzero $P$ of degree at most $B$,
the hits of $P$ lie in the union of at most $A(B)$ hyperplanes
$x_i=e$ with $i\in I$ and $e\in\Sigma(i)$.
\end{definition}

After a coordinate is deleted as in Lemma~\ref{lem:basic}, the hits for
the smaller product are hits for the same set $I$ in the original one.
A cover bound for $\AG^n$ therefore serves for all the smaller
products that occur below. Put
\[
     h_n=n+|G|\binom n2,
\]
an upper bound for the number of basic hyperplanes of the forms $x_i=0$
and $x_i=\xi x_j$ with $i<j$ among parameter coordinates.

\begin{proposition}\label{prop:recursion}
Suppose that $\Sigma$ admits covers with bound $A(B)$.
Put $H_B=h_n+4^nA(B)$ and
\begin{equation}\label{eq:recursion}
   F_0=1,\qquad F_j=B+H_BBF_{j-1}\quad(1\le j\le n),\qquad F(B)=BF_n .
\end{equation}
Then the sum of the degrees of the optima of every locally closed
$Y\subset\AG^n_\C$ of degree at most $B$ is at most $F(B)$. If $Y$ is
irreducible and contained in no proper special flat, then the
intersections of $Y$ with special flats $T$ with $\dim T+\dim Y<n$ lie
in a proper Zariski closed subset of $Y$ of degree at most $F(B)$.
\end{proposition}

\begin{proof}
We first show that an irreducible closed $Y$ of degree at most $B$, in
a product of $j$ of the lines, has optima of total degree at most
$F_j$. For $j=0$ the only such $Y$ is a point. Let $j\ge1$. If $Y$ lies
in a basic hyperplane, Lemma~\ref{lem:basic} reduces to $j-1$.

Suppose not. The variety $Y$ contributes at most $B$. Let $Z$ be a
proper optimum. If an equation $x_i=0$ or $x_i=\xi x_j$ holds on $Z$,
then $Z$ lies in one of at most $h_n$ basic hyperplanes. Otherwise
Lemma~\ref{lem:projection} applies. There are at most $2^n$ choices of
$I$ and at most $2^n$ polynomials for each. The tuple $c$ of the lemma
is a hit of one of them. By the cover property it lies on a hyperplane
$x_i=e$ with $i\in I$ and $e\in\Sigma(i)$. Since $x_i=c_i$ on $Z$,
this basic hyperplane contains $Z$. Altogether at most $H_B$ basic
hyperplanes contain all proper optima, and none contains $Y$.

Let $L$ be one of them. By (D3) the components of $Y\cap L$ have total
degree at most $B$. An optimum $Z\subset L$ of $Y$ lies in one of these
components $W$. It is optimal in $W$, since the competitors in $W$ are
competitors in $Y$ and defects do not depend on the ambient variety.
By Lemma~\ref{lem:basic} and induction the optima of $W$ have total
degree at most $F_{j-1}$. Summing over $L$ and $W$ gives
$F_j\le B+H_BBF_{j-1}$.

A reducible closed $Y$ has at most $B$ components, each of degree at
most $B$. Each optimum of $Y$ lies in a component and is optimal there.
This gives $F(B)$. If $Y$ is locally closed, closure identifies the
irreducible relatively closed subsets of $Y$ with the irreducible
closed subsets of $\overline Y$ meeting $Y$. Degrees and special closures
are unchanged. A competitor in $\overline Y$ of such a closure meets
$Y$, so optima of $Y$ have optimal closures in $\overline Y$.

For the last assertion note that $\delta(Y)=n-\dim Y$. Let $p\in Y\cap
T$ with $\dim T+\dim Y<n$. Then $\delta(\{p\})\le\dim T<\delta(Y)$.
Among the irreducible relatively closed subsets of $Y$ containing $p$
with defect at most $\delta(\{p\})$, choose one of maximal dimension,
$Z$. A strictly larger one of defect at most $\delta(Z)$ would
contradict the choice. Hence $Z$ is a proper optimum. The union of the
proper optima is a proper closed subset of degree at most $F(B)$.
\end{proof}

\subsection{Listing}
For the algorithm we need to locate the hits, not only to count the
hyperplanes.

\begin{definition}\label{def:located}
Let $B\ge1$. We say that $\Sigma$ \emph{admits located covers in
degree $B$} if there is an algorithm with the following property. Its
input is a number field $K\supseteq\Q(G)$, a set $I$ and a nonzero
$P\in K[x_I]$ of degree at most $B$. Its output
is a finite set $\mathcal L\subset\Qbar$ such that every hit of $P$
has some coordinate in $\mathcal L$.
\end{definition}

Algebraic numbers are given by their minimal polynomials and isolating
rational boxes. The set $\Sigma$ has \emph{decidable membership} if each
$\Sigma_k$ does.

\begin{proposition}\label{prop:listing}
Suppose that $\Sigma$ admits located covers in degree $B$ and has
decidable membership. Let $Y$ be locally closed of degree at most $B$,
given by a Boolean combination of polynomial equations over $\Qbar$. Then one can list the optima of $Y$, their
defects and their special closures.
\end{proposition}

\begin{proof}
Polynomial ideal algorithms over number fields compute irreducible
components, dimensions, inclusions and the linear forms in a given
ideal. On a given irreducible $Z$ they detect the constant
coordinates and their values, and every equation $x_i=\xi x_j$ that
holds. With the membership test this computes $\cl Z$ and $\delta(Z)$.

As in the proof of Proposition~\ref{prop:recursion} the optima of $Y$
are the optima of $\overline Y$ that meet $Y$. Build a finite tree. The
root is labelled by the components of $\overline Y$. At a node labelled
by an irreducible closed $W$ in a product of $j$ lines, record $W$ as a
candidate. If $W$ lies in a basic hyperplane, pass to the smaller
product. Otherwise the children are the components of $W\cap L$, for
the following hyperplanes $L$. First the $h_n$ hyperplanes $x_i=0$ and
$x_i=\xi x_j$. Next, for every $I$, compute the polynomials of
Lemma~\ref{lem:projection} over a number field $K$ containing $G$ and
the equations of $W$. Apply the located cover to each and take the
hyperplanes $x_i=b$ for every $i\in I$ and every $b\in\mathcal
L\cap\Sigma(i)$. The ambient dimension drops at each step, so the tree
is finite.

The argument of Proposition~\ref{prop:recursion} shows that every
optimum of $\overline Y$ is a candidate. This finite list may be
longer than the bound $F(B)$. Discard the candidates not meeting $Y$
and compute the defects of the others. Remove each candidate that is
strictly contained in a candidate of no greater defect. An optimum is
never removed. If $Z$ is not optimal, choose among the irreducible
closed $W\supsetneq Z$ in $\overline Y$ with $\delta(W)\le\delta(Z)$ one
of maximal dimension. It is optimal, hence a candidate, and it removes
$Z$.
\end{proof}

\subsection{Sets of small height with decidable membership}
On a parameter line we have
$|h(f_c(x))-d\,h(x)|\le h(c)+\log2$. For $g\in\Qbar[X]$ of degree $e$
the computable constant $C_g$ of Lemma~\ref{lem:local} satisfies
$|h(g(z))-e\,h(z)|\le C_g$.

\begin{lemma}\label{lem:decidable}
Membership of an algebraic number in $\pc$ or in $\Prep(g_k)$ is
decidable, and the heights $d\kk$ and $\Hd_{g_k}$ of algebraic numbers
are computable.
\end{lemma}

\begin{proof}
We treat $g=g_k$. For a parameter $c$, take the one-step comparison constant
$C(c)=h(c)+\log2$ and run the escape test against $C(c)/(d-1)$ on the orbit
of $0$. Iterate $z$ in a number field containing $z$ and the coefficients of
$g$. If $h(z)>C_g/(e-1)$ then
$h(g(z))>h(z)$, and the heights increase from then on. Stop when the
orbit repeats or when a rational upper bound for $C_g/(e-1)$ falls
below a rational lower bound for the height of an iterate, the
approximations having error at most one. If the orbit never repeats, it
is infinite in a fixed number field, so its heights are unbounded by
Northcott's theorem and the test eventually succeeds. The estimate
$|e^{-j-1}h(g^{j+1}(z))-e^{-j}h(g^j(z))|\le C_ge^{-j-1}$ computes
$\Hd_g(z)$ with a geometric error.

\end{proof}

\begin{remark}\label{rem:theta}
Membership in $\{h^*\le\eta\}$ for a given rational $\eta$ need not be
decidable, since $h^*(z)=\eta$ cannot be excluded by approximation. But for
each rational $\eta>0$ there is a computable real $\theta\in[\eta/2,\eta]$
different from every value of every $h^*$ at an algebraic number, and
membership in $\{h^*\le\theta\}$ is decidable. Enumerate the pairs consisting
of an algebraic number and a line type. Inside $[\eta/2,\eta]$ choose nested
closed rational intervals of positive length, each at most a quarter of the
previous one. At step $i$ the interval excludes the $i$-th height value with
certified strict separation. Two disjoint candidate subintervals and a
sufficiently accurate approximation of that value suffice. The intervals shrink
to a computable $\theta$ distinct from all values. To decide $h^*(z)\le\theta$
approximate both numbers until they separate. Thus in part 2 of
Theorem~\ref{thm:zp} one may take the sets $\{h^*\le\theta\}$ with
$\theta=\theta(\eta(B))$.
\end{remark}

The height $\kk$ is invariant under $G$, since $\xi$ conjugates $f_c$
to $f_{\xi c}$ and heights are invariant under roots of unity. Hence
$\{\kk\le\theta\}$ is $G$-stable and contains $0$.
\section{Effective cuts and the proof of Theorem~\ref{thm:zp}}\label{sec:cutting}

We now verify the cover properties of Section~\ref{sec:recursion}.
The coefficients of the polynomials in Lemma~\ref{lem:projection} are
arbitrary complex numbers. We eliminate them with a determinant on
several copies of the product, and then cut the zero set of that
determinant by small sections. The polynomials $g_k$ have arbitrary
algebraic coefficients, so their canonical metrics differ from the
standard ones at finitely many places. We therefore construct the
sections on the image of a finite iterate in projective space, where the
height is the ordinary one.

\subsection{A strict cut on a variety}
As in Section~\ref{sec:small} we consider a product of $N$ lines, each a
parameter line or a dynamical line of one of the $g_k$. A line may occur
several times. We call two coordinates of the same dynamical line
\emph{copies}. For $x\in(\PP^1)^N(\Qbar)$ put $H(x)=\sum_ih^*(x_i)$, where
the point at infinity has height zero on every line. The \emph{essential
minimum} of $H$ on an irreducible closed subvariety $\overline V$ of
$(\PP^1)^N$ is the supremum, over the proper closed subsets $Z$, of the
infimum of $H$ on $\overline V(\Qbar)\setminus Z$. The same definition
applies to the ordinary height on a subvariety of $\PP^M$.

On $\PP^M$ we use the absolute logarithmic height
$h(z)=\sum_v(n_v/[F:\Q])\log\max_i|z_i|_v$ for $z\in F^{M+1}\setminus\{0\}$,
and on $\C^{M+1}$ we write $\|z\|_\infty=\max_i|z_i|$. The first step is a
small section with a quantitative bound.

\begin{lemma}\label{lem:section}
Let $\mathcal V\subset\PP^M_\Q$ be closed, irreducible and reduced over
$\Q$, of dimension $\varrho$, and suppose that the essential minimum
$\beta$ of $h$ on $\mathcal V$ is positive. For every real $t$ with
$0<t<\beta/(\varrho+1)$ there are an integer $m\ge1$ and a homogeneous form
$\Theta\in\Z[z_0,\ldots,z_M]$ of degree $m$, vanishing on no geometric component
of $\mathcal V$, such that $|\Theta(z)|\le e^{-mt}\|z\|_\infty^m$ for every $z$ on
the complex affine cone over $\mathcal V$.
\end{lemma}

\begin{proof}
Give $\mathcal O(1)$ on $\mathcal V$ the maximum metric. At a prime it is
the metric of the model given by the closure of $\mathcal V$ in $\PP^M_\Z$.
At infinity a section $s$ of degree $k$ has norm $|s(z)|/\|z\|_\infty^k$.
This metric satisfies the hypotheses of Zhang~\cite[(1.2)--(1.3)]{Zhang}.
Indeed the smooth weights $(2j)^{-1}\log\sum_i|z_i|^{2j}$ differ from
$\log\|z\|_\infty$ by at most $\log(M+1)/(2j)$, and adding a proportion
tending to zero of the Fubini--Study weight makes them strictly positive on
$\PP^M(\C)$. Let $h_{\mathcal V}$ be the normalized height of $\mathcal V$.
The first successive minimum is $\beta$, and the others are nonnegative since
$h\ge0$. By Zhang~\cite[(1.10)]{Zhang}, $h_{\mathcal V}\ge\beta/(\varrho+1)$.
Section 1 of~\cite{Zhang} works on an irreducible projective variety over
$\Q$, with no smoothness or geometric irreducibility assumption.

Fix $t'$ with $t<t'<\beta/(\varrho+1)$. The sections of $\mathcal O(k)$ on
$\mathcal V$ with norm at most one at every prime form a lattice of full rank
in the rational space $H^0(\mathcal V,\mathcal O(k))$. By
Zhang~\cite[(1.7)]{Zhang} the logarithm of the volume of the archimedean
unit ball relative to this lattice is
$(\deg\mathcal V/\varrho!)\,h_{\mathcal V}k^{\varrho+1}+o(k^{\varrho+1})$.
Shrinking the ball by the factor $e^{-kt'}$ subtracts $kt'N_k$, where
$N_k=\dim H^0(\mathcal V,\mathcal O(k))=(\deg\mathcal V/\varrho!)k^\varrho
+O(k^{\varrho-1})$. The leading coefficient becomes
$(\deg\mathcal V/\varrho!)(h_{\mathcal V}-t')>0$, so for large $k$ the
logarithmic volume exceeds $N_k\log2$. Minkowski's theorem, as at the
beginning of the proof of Zhang~\cite[(1.8)]{Zhang}, gives a nonzero section
$s$ of norm at most one at every prime with
$|s(z)|\le e^{-kt'}\|z\|_\infty^k$ on the complex cone.

For large $k$ the restriction of forms of degree $k$ to
$H^0(\mathcal V,\mathcal O(k))$ is surjective, by Serre vanishing for the
ideal sheaf. So $s$ is represented by a form with rational coefficients. Let
$\widehat{\mathcal V}\subset\AG^{M+1}_\Q$ be the affine cone over
$\mathcal V$. It is irreducible and reduced over $\Q$, and its integral
coordinate ring $\mathcal A=\Z[z]/(I(\widehat{\mathcal V})\cap\Z[z])$ is
graded. For a prime $p$ and a point $z$ of $\widehat{\mathcal V}$ over
$\overline\Q_p$ with $\max_i|z_i|_p\le1$, the bound on the norm gives
$|s(z)|_p\le\max_i|z_i|_p^k\le1$. By Lemma~\ref{lem:den}, $s$ is integral
over $\mathcal A$. So $\mathcal A[s]$ is generated as an
$\mathcal A$-module by the powers of $s$ below the degree of a monic equation,
and one positive integer $D$ clears all their denominators. Hence
$Ds^j\in\mathcal A$ for every $j\ge0$. The element $Ds^j$ is homogeneous of
degree $kj$ and the ideal is homogeneous, so the part of degree $kj$ of any
integral representative of $Ds^j$ still represents it. Choose $j$ with
$D\le e^{kj(t'-t)}$, put $m=kj$ and let $\Theta$ be this representative. It is
nonzero in the domain $\mathcal A$, and on the complex cone
\[
 |\Theta(z)|=D|s(z)|^j\le De^{-kjt'}\|z\|_\infty^{kj}\le e^{-mt}\|z\|_\infty^m .
\]
Finally the Galois group permutes the geometric components of $\mathcal V$
transitively. A form with rational coefficients that vanishes on one of them
vanishes on all of them, hence on $\mathcal V$. So $\Theta$ vanishes on no
geometric component.
\end{proof}

A single denominator $D$ for all powers of $s$ is essential. Clearing the
denominator of one section and then taking powers would multiply the
denominator at each step.

We compare $H$ with the ordinary height. For a coordinate $i$ and $l\ge1$
let $Q_{i,l}$ be $P_l$ if $i$ is a parameter coordinate and $g_k^l$ if $i$
is a coordinate of $g_k$, and let $D_{i,l}$ be its degree, $d^{l-1}$ or
$d_k^l$. Put
\[
 H_l(x)=\sum_iD_{i,l}^{-1}h(Q_{i,l}(x_i)),
\]
and let $E_l$ be the sum over $i$ of $2d^{1-l}/(d-1)$ for parameter
coordinates and of $C_{g_k}/((d_k-1)d_k^l)$ for coordinates of $g_k$. Then
$E_l$ is rational and tends to zero, and Lemma~\ref{lem:local} gives
\begin{equation}\label{eq:Hl}
 |H(x)-H_l(x)|\le E_l\qquad(x\in(\PP^1)^N(\Qbar)).
\end{equation}
A coordinate equal to infinity contributes zero to both $H$ and $H_l$. Let $L_l$ be the least common multiple of the
$D_{i,l}$ and put $w_i=L_l/D_{i,l}$. Let
$\iota_l:(\PP^1)^N\to\PP^M$ apply $Q_{i,l}$ to the $i$-th factor and then
take all products, over $i$, of the monomials of degree $w_i$ in the
homogeneous coordinates of the $i$-th factor. It is finite onto its closed
image, being a finite morphism followed by a closed embedding. At every place
the largest of these monomials in absolute value is a product of extreme
monomials $u_i^{w_i}$ or $v_i^{w_i}$, of absolute value
$\prod_i\max(|u_i|,|v_i|)^{w_i}$. Hence
\begin{equation}\label{eq:segre}
 h(\iota_l(x))=\sum_iw_i\,h(Q_{i,l}(x_i))=L_lH_l(x).
\end{equation}
No integrality of the coordinates is assumed, and the places of bad reduction
of the $g_k$ are already accounted for.

\begin{lemma}\label{lem:strictcut}
Let $V\subset\AG^N$ be closed and irreducible over $\Qbar$, given by
equations over a number field, and suppose that the essential minimum
$\alpha$ of $H$ on its closure $\overline V\subset(\PP^1)^N$ is positive. A
search given $V$ terminates and returns a rational $b_V>0$ and a polynomial
$R$ with algebraic coefficients, not vanishing identically on $V$, such that
$R(x)=0$ for every algebraic $x\in V$ with $H(x)\le b_V$.
\end{lemma}

\begin{proof}
For $l\ge1$ let $\mathcal V_l\subset\PP^M_\Q$ be the reduced union of the
Galois conjugates of $\iota_l(\overline V)$, computed by elimination over a
finite normal field of definition. It is irreducible over $\Q$, and its
dimension is $\varrho=\dim V$ since $\iota_l$ is finite. Let $\beta_l$ be its
essential minimum for $h$. We claim that $\beta_l\ge L_l(\alpha-E_l)$. Let
$u<\alpha$. The points of $\overline V$ with $H<u$ lie in a proper closed
subset $Z_u$. If $y=\iota_l(x)$ has $h(y)<L_l(u-E_l)$, then $H(x)<u$
by~\eqref{eq:Hl} and~\eqref{eq:segre}, so $y\in\iota_l(Z_u)$, a closed subset
of smaller dimension. The ordinary height is invariant under Galois
conjugation. Hence the points of $\mathcal V_l$ of height below
$L_l(u-E_l)$ lie in the union of the conjugates of $\iota_l(Z_u)$, which
misses a dense open subset of each component. Let $u$ increase to $\alpha$.
Only the ordinary height is conjugated here. The canonical heights of the
$g_k$ need not be invariant under conjugation over $\Q$.

The search runs over all $l,m,q\ge1$ and forms $\Theta\in\Z[z]$ of degree $m$,
dovetailed, and stops at the first data with
\begin{equation}\label{eq:search}
 q>2mL_lE_l,\qquad \Theta\notin I(\mathcal V_l),\qquad
 |\Theta(z)|\le2^{-q}\quad(z\in\widehat{\mathcal V}_l(\C),\ \|z\|_\infty=1),
\end{equation}
where $\widehat{\mathcal V}_l$ is the affine cone over $\mathcal V_l$.
Ideal membership is decidable. The inequality is decidable by quantifier
elimination over the real numbers in the real and imaginary parts, since
$\|z\|_\infty=1$ is a finite Boolean combination of the conditions
$|z_i|^2\le1$ and $|z_i|^2=1$. The search makes no comparison with $\alpha$.

The search terminates. Choose $l$ with $2E_l<(\alpha-E_l)/(\varrho+1)$, and
then $t$ with $2L_lE_l<t<L_l(\alpha-E_l)/(\varrho+1)\le\beta_l/(\varrho+1)$.
Lemma~\ref{lem:section} gives a form of some degree $m_0$ with the bound
$e^{-m_0t}$. Its $j$-th power has degree $m=m_0j$, vanishes on no component
of $\mathcal V_l$, and is bounded by $e^{-mt}$ on the cone where
$\|z\|_\infty=1$. Put $q=\lfloor mt\rfloor$. Then $q\log2\le mt$, so
$e^{-mt}\le2^{-q}$. Also $q>mt-1>2mL_lE_l$ for large $j$, since
$t>2L_lE_l$.

Let $(l,m,q,\Theta)$ be the data found. On the affine chart use the homogeneous
coordinates $(1,Q_{i,l}(x_i))$ on each factor, and put $R(x)=\Theta(\iota_l(x))$.
This is a polynomial with algebraic coefficients. The form $\Theta$ has rational
coefficients and does not vanish on $\mathcal V_l$, so it vanishes on none of
the conjugate components. One of them is $\iota_l(\overline V)$, and $V$ is
dense in $\overline V$. So $R$ does not vanish identically on $V$.

Let $x\in V$ be algebraic with $R(x)\ne0$, and let $z=\iota_l(x)\in
F^{M+1}$ for a number field $F$. At a finite place $|\Theta(z)|_v\le
\max_i|z_i|_v^m$, since $\Theta$ has integer coefficients. Every embedding of $F$
into $\C$ maps $z$ to a point of the cone over $\mathcal V_l$, since
$\mathcal V_l$ is defined over $\Q$ and contains $\iota_l(\overline V)$. There
$|\Theta|\le2^{-q}\|\cdot\|_\infty^m$. The archimedean weights add up to one, so
the product formula gives $0\le m\,h(\iota_l(x))-q\log2$. By~\eqref{eq:segre}
and~\eqref{eq:Hl},
\[
 H(x)\ge\frac{q\log2}{mL_l}-E_l>\frac{q}{2mL_l}-E_l=:b_V ,
\]
and $b_V>0$ by~\eqref{eq:search}. Hence $R(x)=0$ whenever $H(x)\le b_V$.
\end{proof}

\subsection{An effective cut}
\begin{lemma}\label{lem:cut}
Suppose that the $g_k$ are pairwise unrelated. Given a nonzero polynomial $P$
with rational coefficients in the coordinates of a product as above, one can
compute a rational $\eps>0$ and a finite list of equations of the following
kinds.
\begin{enumerate}
\item[(i)] A nonconstant polynomial equation $u(x_i)=0$ with $u\in\Z[X]$.
\item[(ii)] An equation $x_i^{d-1}=x_j^{d-1}$ between distinct
parameter coordinates.
\item[(iii)] An equation $F(x_i,x_j)=0$ between two copies, with
$F\in\Z[X,Y]$ nonzero and without factors depending on only one
variable.
\end{enumerate}
Every algebraic zero of $P$ whose coordinates all satisfy $h^*\le\eps$
satisfies one of the listed equations.
\end{lemma}

An equation of kind (iii) has finite fibers in both directions. The
list may be empty.

\begin{proof}
We build a finite tree of closed subvarieties of affine space, each
irreducible over $\Qbar$ and given by equations over a number field,
starting with the irreducible components of $P=0$ over $\Qbar$. At a node
$V$ we first apply three terminal tests, all decidable by elimination and
factorization over number fields.
\begin{enumerate}
\item[(T1)] $V$ has a constant coordinate $x_i=\alpha$. The minimal
polynomial of $\alpha$ over $\Q$, with denominators cleared, vanishes on $V$.
This gives an equation of kind (i).
\item[(T2)] $V$ lies on $x_i=\xi x_j$ with $\xi\in G$. Then
$x_i^{d-1}=x_j^{d-1}$ holds on $V$.
\item[(T3)] For two copies $x_i,x_j$, the projection of $V$ to $(x_i,x_j)$ is
not dense. If (T1) fails, this projection is a curve projecting onto both
factors. Multiply a defining irreducible polynomial over a finite normal
field by its distinct conjugates and clear denominators. Every factor of the
result involves both variables, since conjugation preserves this property.
The result is of kind (iii) and vanishes on $V$.
\end{enumerate}

Let $V$ pass none of the tests. We claim that the essential minimum of $H$
on $\overline V$ is positive. Otherwise, for every $k$ the points of $V$ with
$H<1/k$ are dense in $V$. Avoiding the first $k$ proper closed subsets of
$V$ defined over $\Qbar$ at step $k$ gives a generic small sequence on $V$.
It is generic also for complex closed subsets, by expanding a complex
relation in a basis of its coefficients over $\Qbar$. Since $V$ lies in the
proper hypersurface $P=0$, its coordinates contain a minimal dependent set.
By Theorem~\ref{thm:mixed} it is not of mixed type. If it consists of
parameter coordinates, Theorem~\ref{thm:class} shows that its image is a
basic hyperplane, so (T1) or (T2) holds. If it consists of dynamical
coordinates, a single one is constant and (T1) holds. Otherwise
Ghioca--Nguyen--Ye~\cite[Theorem 1.1(2)]{GNY2} give a preperiodic curve for
two of them projecting onto both factors. By unrelatedness the two
coordinates are copies, and (T3) holds. This proves the claim.

Lemma~\ref{lem:strictcut} now gives $b_V$ and $R$. The children of $V$ are
the irreducible components over $\Qbar$ of $V\cap\{R=0\}$. Their dimension
is smaller, so the tree is finite. Take for $\eps$ the minimum of $1$ and
the rationals $b_V/N$ over the internal nodes, and list the equations found
at the terminal nodes. An algebraic zero of $P$ whose coordinates satisfy
$h^*\le\eps$ has $H\le b_V$ at every internal node containing it. So it lies
in a child, and it reaches a terminal node, whose equation it satisfies.
\end{proof}

If (T3) is applied to every pair of dynamical coordinates, not only to
copies, the same proof works without the unrelatedness hypothesis. The
equations of kind (iii) then link two arbitrary dynamical coordinates. Indeed
in the proof of the claim Ghioca--Nguyen--Ye still give a pair of dynamical
coordinates with a nondense projection. We use this variant only in
Proposition~\ref{prop:gap} below.

\subsection{The cover}
Let $I$ be a nonempty set of coordinates of $\AG^n$, put $m=|I|$, and
let $\mu_1,\ldots,\mu_s$ be the monomials of degree at most $B$ in
$x_I$, so $s=\binom{m+B}{m}$. Consider $s$ copies of the product of the
lines in $I$, with coordinates $x^{(1)},\ldots,x^{(s)}$, and put
\[
  \Delta_{I,B}=\det\big(\mu_k(x^{(l)})\big)_{1\le k,l\le s}.
\]
This is a nonzero integer polynomial, because the monomials are
linearly independent functions. Apply Lemma~\ref{lem:cut} to
$\Delta_{I,B}$. Let $\eps_{I,B}$ be the allowance, let $U_{I,B}$ be the
sum of the degrees of the equations of kind (i), and let $V_{I,B}$ be
the sum of the degrees of the equations of kind (iii). Put
\[
 A(B)=\max_I\Big(U_{I,B}+(s-1)\big(m^2|G|+2V_{I,B}\big)\Big),\qquad
 \eta(B)=\min_{B'\le B}\min_I\eps_{I,B'} .
\]
Both are computable.

\begin{proposition}\label{prop:cover}
The standard choice, and every choice of sets in
$\{h^*\le\eta(B)\}$, admit covers with bound $A(B)$.
\end{proposition}

\begin{proof}
Let $P\in\C[x_I]$ be nonzero of degree at most $B$. If
$c^{(1)},\ldots,c^{(s)}$ are hits of $P$, then the coefficient vector of
$P$ is a nonzero vector in the kernel of the matrix
$(\mu_k(c^{(l)}))$. Hence $\Delta_{I,B}(c^{(1)},\ldots,c^{(s)})=0$, and
by Lemma~\ref{lem:cut} the tuple satisfies a listed equation. The
coordinates of one row are distinct lines, since the $g_k$ are
distinct. So every equation of kind (iii) connects two different rows.
An equation of kind (ii) inside a row fails for a hit.

First cover the hits having a coordinate $c_i$ that is a root of an
equation of kind (i) for some copy of $i$. This takes at most
$U_{I,B}$ hyperplanes $x_i=c_i$. Now choose rows greedily among all
remaining hits, including those already chosen. A hit is admissible
as the next row if it satisfies two conditions. First, none of its
parameter entries lies in the $G$-orbit of a parameter entry of an
earlier row. Second, for every earlier row and every equation of kind
(iii) between any copies of two coordinates, it avoids the fibers over
the entries of that row. For one earlier
row this forbids at most $m^2|G|+2V_{I,B}$ values of single
coordinates. If $s$ rows were chosen, they would satisfy no listed
equation, a contradiction. So the choice stops after at most $s-1$
rows. Then every remaining hit takes a forbidden value in some
coordinate. The forbidden values $e$ with $e\notin\Sigma(i)$ carry no
hits, and a rotation of an entry of $\Sigma_0$ lies in $\Sigma_0$.
Thus at most $A(B)$ hyperplanes $x_i=e$ with $e\in\Sigma(i)$ cover all
hits.
\end{proof}

The cover does not depend on the coefficients of $P$, and no search for
the rows is needed. The next proposition locates the hits when the
coefficients are algebraic. Its point is that the height allowance does
not depend on the field of coefficients.

\begin{proposition}\label{prop:located}
Let $K\supseteq\Q(G)$ be a number field containing the coefficients of all
the $g_k$, and let $P\in K[x_I]$ be nonzero of degree at most $B$. Let $c$ be an algebraic point with
$P(c)=0$, whose coordinates satisfy $h^*\le\eta(B)$ and whose
parameter entries are nonzero and lie in distinct $G$-orbits. Then
some coordinate satisfies $[K(c_i):K]\le A(B)$. In particular the
standard choice, and every choice of sets in $\{h^*\le\eta(B)\}$, admit
located covers in degree $B$.
\end{proposition}

\begin{proof}
Run the greedy choice of the previous proof, drawing the rows from the
simultaneous $K$-conjugates of $c$. These are zeros of $P$, they have
the same heights since $K$ contains the coefficients of the $g_k$, and their
parameter entries are still nonzero and in distinct orbits. Membership
in the sets $\Sigma(i)$ plays no role in the argument. At each step at
most $A(B)$ values of single coordinates are forbidden. The
conjugates of $c$ are equidistributed in each coordinate among the
$[K(c_i):K]$ conjugates of $c_i$. So one forbidden value of the
coordinate $i$ excludes a fraction at most $1/[K(c_i):K]$ of them. If
every $[K(c_i):K]$ exceeded $A(B)$, an admissible row would remain at
every step, and we could choose $s$ rows. This is impossible.

For the last assertion, given $K$ and $P$ as in
Definition~\ref{def:located}, first replace $K$ by the field generated over
it by the coefficients of all the $g_k$. Note that $h(c)\le\log2+d\kk(c)$
by~\eqref{eq:heightbound} and $|h(z)-\Hd_{g_k}(z)|\le C_{g_k}/(d_k-1)$ by
Lemma~\ref{lem:local}. Hence the coordinates in question have bounded Weil
height and absolute degree at most $[K:\Q]A(B)$. They lie in a finite computable
set, obtained by listing integer polynomials whose coefficients are
bounded through the Mahler measure.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:zp}]
Part 1 and part 3 follow from Propositions~\ref{prop:cover}
and~\ref{prop:recursion}, with $F$ given by~\eqref{eq:recursion}.
Part 2 follows from Propositions~\ref{prop:located}
and~\ref{prop:listing}, with membership decided by
Lemma~\ref{lem:decidable}. For sets $\{h^*\le\eta(B)\}$ the decidability is
supplied by Remark~\ref{rem:theta}, which replaces $\eta(B)$ by a computable
$\theta\in[\eta(B)/2,\eta(B)]$. For the standard choice the sets are
$\{h^*=0\}$.
\end{proof}

The recursive function $F$ is not given by a formula. It is built
from $A(B)$, which in turn comes from the search of Lemma~\ref{lem:cut}, a
terminating procedure whose output we cannot bound in advance.

We now identify the special flats on the dynamical block. For a subvariety of
$\AG^b$ write $\varphi=(g_1,\ldots,g_b)$. An irreducible closed $V\subset\AG^b$ is
\emph{preperiodic} if the closures of $\varphi^{M+P}(V)$ and $\varphi^M(V)$
agree for some $M\ge0$, $P\ge1$.

\begin{lemma}\label{lem:prep}
Let $g_1,\ldots,g_b$ be nonexceptional and pairwise unrelated. An irreducible closed subvariety of
$\AG^b$ is preperiodic under $\varphi$ if and only if it is a special flat for the
standard choice.
\end{lemma}

\begin{proof}
A special flat is a product of points $y_k=e_k$ with $e_k\in\Prep(g_k)$ for
$k\in J$ and free lines for $k\notin J$. Since each $g_k$ is surjective on
$\AG^1$, $\varphi^N$ maps it onto the flat with $y_k=g_k^N(e_k)$. These flats
repeat, so it is preperiodic.

Conversely let $V$ be preperiodic. A coordinate $y_k$ that is constant on $V$,
equal to $p$, satisfies $g_k^{M+P}(p)=g_k^M(p)$, so $p\in\Prep(g_k)$. Let $L$
be the flat of all constant coordinates of $V$. It is a special flat and
$V\subset L$, so we must show that $V=L$. Let $J$ be the set of nonconstant
coordinates and $V'\subset\AG^J$ the image of $V$, which is irreducible and
preperiodic under $(g_k)_{k\in J}$ with $\dim V'=\dim V$. It suffices to show
$V'=\AG^J$. The closure $\overline{V'}$ in $(\PP^1)^J$ is preperiodic, since the
map is projective and fixes infinity. Ghioca, Nguyen and
Ye~\cite[Theorem 1.3]{GNY2} give a finite set of pairs $(i,j)$ in $J$, with
$i=j$ allowed, and curves $C_{ij}\subset\PP^1\times\PP^1$ preperiodic under
$(g_i,g_j)$, such that $\overline{V'}$ is an irreducible component of
$\bigcap\pi_{ij}^{-1}(C_{ij})$. Replace each $C_{ij}$ by the component
containing the image of $\overline{V'}$. It is again preperiodic. Since $y_i$
and $y_j$ are not constant, the image of $V'$ in the $(y_i,y_j)$-plane is
infinite and contained in $C_{ij}$. If $i=j$ the image lies in the diagonal, so
$C_{ii}$ is the diagonal and imposes no condition. Suppose $i\ne j$. Then
$C_{ij}$ projects onto both factors. Some image of $C_{ij}$ under an
iterate of $(g_i,g_j)$ is a periodic curve, of period $P$ say, and if $s$ is
the degree of $(g_i^P,g_j^P)$ on it, comparing degrees of the two projections
gives $s=d_i^P=d_j^P$. Hence the affine part of $C_{ij}$ is an irreducible
curve preperiodic under $(g_i^P,g_j^P)$ and projecting onto both factors, with
$d_i^P=d_j^P$, which unrelatedness excludes. So there are no pairs with
$i\ne j$, the intersection is all of $(\PP^1)^J$, and $V'=\AG^J$. Hence
$V=L$.
\end{proof}

Thus Theorem~\ref{thm:zp} bounds the intersections of $Y$ with actual
preperiodic subvarieties of excessive codimension, on the dynamical block.

\begin{remark}\label{rem:projective}
The dynamical version extends to locally closed subsets of $(\PP^1)^b$
with Segre degree, since infinity is fixed by each $g_k$. For an
irreducible input in a face at infinity delete those coordinates.
Otherwise pass to the affine part, and treat optima in a face by the
component argument of Proposition~\ref{prop:recursion} inside the
face. Each face is cut out by linear equations in Segre coordinates.
In the affine chart the ordinary degree is at most the Segre degree,
by projection to $1,x_1,\ldots,x_b$. Conversely the Segre degree of a
closure of dimension $s$ is at most $b^s$ times the affine degree, by
cutting with $s$ general Segre hyperplanes. An optimum meeting the
affine chart restricts to an optimum there. Induction on $b$ gives
recursive bounds and the listing. At positive thresholds one also
allows infinity among the constants.
\end{remark}

\begin{remark}\label{rem:qualitative}
On the dynamical block alone a weaker, qualitative form of
Theorem~\ref{thm:zp} follows from the uniform theorems of~\cite{DMhigher,JY}.
In the unrelated case a component of the closure of the preperiodic points of a
variety is a coordinate flat, by the pair classification~\cite[Theorem
1.1(2)]{GNY2}. Apply DeMarco--Mavraki~\cite[Theorem 1.6]{DMhigher}, or
Ji--Yap~\cite[Theorem 1.4]{JY} in common degree, to the components of the
projective closure of the zero set of the polynomial in
Lemma~\ref{lem:projection}. Components with a constant coordinate are treated
directly. This bounds the number of coordinate hyperplanes needed to cover its
preperiodic points. Then Proposition~\ref{prop:recursion} gives a bound for the
optima of every defect, at height zero, without an algorithm. In common degree
the quantitative fundamental inequality of Mavraki and Yap~\cite[Theorems 1.1
and 4.11]{MY}, in the form of Corollary 8.6 of~\cite{JY}, gives an explicit cut
once a positive lower bound for the canonical height of the variety is known.
Proposition~\ref{prop:gap} below shows that the degree alone gives no such
bound, and computes one for varieties projecting onto every factor. So on the
dynamical block what is new is the computability and the listing, also for
unequal degrees, where the qualitative statement of~\cite{DMhigher} already holds. The parameter height is not covered by these theorems.
\end{remark}

We now make the comparison with the height of a variety precise. Let
$g_1,\ldots,g_n\in\Qbar[X]$ be nonexceptional of a common degree $e\ge2$ and
let $\varphi=(g_1,\ldots,g_n)$ act on $(\PP^1)^n$. Let $\overline L$ be
$\mathcal O(1,\ldots,1)$ with the sum of the metrics of
Section~\ref{sec:small}, so that the height of a point is $H$. For an
irreducible subvariety $X$ of $(\PP^1)^n$ over $\Qbar$ let
\[
 \Hd_\varphi(X)=\frac{c_1(\overline L)^{\dim X+1}\cdot X}{(\dim X+1)\deg_L X}
\]
be its normalized canonical height, and let $e_1(X)$ be the essential minimum
of $H$ on $X$. Two standard facts are used. First, by Yuan and
Zhang~\cite[Theorem 5.3.3]{YZ}, as in the proof of Lemma~\ref{lem:supports},
\begin{equation}\label{eq:zhangineq}
 \frac{e_1(X)}{\dim X+1}\le\Hd_\varphi(X)\le e_1(X).
\end{equation}
Second, $\varphi^*\overline L$ is isometric to $\overline L^{\otimes e}$, so
the projection formula gives $\Hd_\varphi(\varphi(X))=e\,\Hd_\varphi(X)$. In
particular a preperiodic $X$ has $\Hd_\varphi(X)=0$.

\begin{proposition}\label{prop:gap}
Let $g_1,\ldots,g_n$, $\varphi$ and $\Hd_\varphi$ be as above. The $g_k$ need
not be distinct or unrelated.
\begin{enumerate}
\item[(a)] If $n\ge2$, there are irreducible curves $X_j\subset(\PP^1)^n$ of
Segre degree one with $\Hd_\varphi(X_j)>0$ and $\Hd_\varphi(X_j)\to0$.
\item[(b)] For every $B\ge1$ one can compute a rational $\rho_B>0$ with the
following property. Let $X\subset(\PP^1)^n$ be irreducible over $\Qbar$, of
Segre degree at most $B$, such that every coordinate projection
$X\to\PP^1$ is surjective. Then either $X$ is preperiodic under $\varphi$ and
$\Hd_\varphi(X)=0$, or $\Hd_\varphi(X)\ge\rho_B/(n+1)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $z_0$ be an integer with $\log|z_0|>C_{g_1}/(e-1)$. By
Lemma~\ref{lem:local}(b) with $l=0$, $\Hd_{g_1}(z_0)>0$. Choose $z_{j+1}$
with $g_1(z_{j+1})=z_j$. Then $\Hd_{g_1}(z_j)=e^{-j}\Hd_{g_1}(z_0)=:a_j$. Let
$X_j=\{z_j\}\times\PP^1\times\{\infty\}^{n-2}$, a curve of Segre degree one.
Its points have $H\ge a_j$, with equality whenever the second coordinate is
preperiodic for $g_2$, and there are infinitely many such points. The proper
closed subsets of $X_j$ are finite, so $e_1(X_j)=a_j$.
By~\eqref{eq:zhangineq}, $a_j/2\le\Hd_\varphi(X_j)\le a_j$.

(b) If $n=1$, the only closed irreducible subvariety that projects surjectively to the line is the whole line. It is invariant and has height zero, so we may take $\rho_B=1$. Assume $n\ge2$.

\emph{Step 1: a finite list of pair curves.} For each set $I$ of at least two coordinates apply the variant of Lemma~\ref{lem:cut}, stated after its
proof, to $\Delta_{I,B}$. Let $\eps_B$ be the minimum of the allowances. Form the finite list $\mathcal C_B$ of triples $(i,j,C)$ as follows. For each equation of kind (iii) found between a copy of $x_i$ and a copy of $x_j$ with $i\ne j$, take the projective closures $C$ of the geometric components in the indicated coordinate order. Include $(i,j,C)$ and $(j,i,\tau(C))$ for each such curve, where $\tau(u,v)=(v,u)$. Each curve in the list projects onto both factors.

Let $X$ be as in (b) with $e_1(X)<\eps_B$, and let $I$ be a set of
coordinates such that the projection of $X$ to $(\PP^1)^I$ is not dominant.
We show that the image of $X$ in the plane of some $x_i,x_j$ with $i\ne j$ in
$I$ lies in a curve $C$ with $(i,j,C)\in\mathcal C_B$. No coordinate is
constant on $X$, so the affine part $X^\circ=X\cap\AG^n$ is dense in $X$. By
Remark~\ref{rem:projective} its closure in $\AG^n$ has degree at most $B$.
By (D1) and (D2) a nonzero polynomial of degree at most $B$ vanishes on its
projection to $\AG^I$. As in the proof of Proposition~\ref{prop:cover},
$\Delta_{I,B}$ vanishes at every $s$-tuple of points of $X^\circ$. The points
of $X^\circ$ with $H<\eps_B$ are dense in $X$, so their $s$-tuples are dense
in the irreducible variety $X^s$. Each such tuple satisfies one of the
finitely many listed equations, so one of them holds on all of $X^s$. It is
not of kind (i), since no coordinate is constant on $X$, and there are no
equations of kind (ii). An equation of kind (iii) between coordinates in two
different rows cannot hold, since these two coordinates define a dominant map
$X^s\to\PP^1\times\PP^1$. So the equation links $x_i$ and $x_j$ in one row,
with $i\ne j$, as claimed.

Apply this to a minimal algebraically dependent set $I$ of coordinates on
$X$. Its proper subsets have dominant projections, so $I=\{i,j\}$, and the
closure of the image of $X$ in the plane of $x_i,x_j$ is a curve $C$ with
$(i,j,C)\in\mathcal C_B$.

\emph{Step 2: deciding the pair curves.} For each $(i,j,C)\in\mathcal C_B$
run two searches in parallel. The first computes the images of $C$ under the
iterates of $\psi=(g_i,g_j)$ by elimination, and stops at a repetition, which
shows that $C$ is preperiodic. The second is the search of
Lemma~\ref{lem:strictcut} for the affine part of $C$, in the product of the
lines of $g_i$ and $g_j$. If it stops, its polynomial vanishes at only
finitely many points of $C$, so the essential minimum of $C$ is at least the
number $b_C$ returned. If the essential minimum of $C$ is positive, the second
search stops. If it is zero, $C$ carries a generic small sequence, and
Ghioca--Nguyen--Ye~\cite[Theorem 1.1(2)]{GNY2} show that $C$ is preperiodic
under $(g_i^u,g_j^v)$ for some $u,v\ge1$ with $e^u=e^v$. Then $u=v$, so $C$
is preperiodic under $\psi$ and the first search stops. A preperiodic curve
has canonical height zero, hence essential minimum zero
by~\eqref{eq:zhangineq}. So exactly one of the searches stops. Let $\rho_B$
be the minimum of $1$, $\eps_B$ and the numbers $b_C$ obtained.

\emph{Step 3: varieties of small essential minimum.} Let $X$ be as in (b)
with $e_1(X)<\rho_B$. We show that $X$ is preperiodic. Put $r=\dim X$. Then
$r\ge1$, since a point does not project onto $\PP^1$. If $r=n$ then
$X=(\PP^1)^n$. Otherwise choose coordinates forming a transcendence basis of
the function field of $X$, which the coordinates generate. Let $i$ be a
coordinate outside the basis. A minimal dependent subset of $\{i\}$ and the
basis contains $i$. By Step 1 it is a pair $\{i,b(i)\}$ with $b(i)$ in the
basis, and the closure $C_i$ of the image of $X$ in the plane of
$x_i,x_{b(i)}$ satisfies $(i,b(i),C_i)\in\mathcal C_B$. The projection maps
a dense set of points of $X$ of small height onto a dense subset of $C_i$,
without increasing the height. So the essential minimum of $C_i$ is at most
$e_1(X)<\rho_B$, and $C_i$ is preperiodic by Step 2.

Write $\psi_i=(g_i,g_{b(i)})$. For $k\ge0$ the image $\varphi^k(X)$ is closed
and irreducible of dimension $r$, and it lies in
\[
 Y_k=\bigcap_i\pi_{i,b(i)}^{-1}\big(\psi_i^k(C_i)\big).
\]
Each $\psi_i^k(C_i)$ is a curve projecting onto both factors. So the
projection of $Y_k$ to the product of the basis lines has finite fibers, and
$\dim Y_k\le r$. Hence $\varphi^k(X)$ is an irreducible component of $Y_k$.
As every $C_i$ is preperiodic, only finitely many sets $Y_k$ occur, each with
finitely many components. So the images $\varphi^k(X)$ take finitely many
values, and $X$ is preperiodic. The dimension count matters here, since a
component of an intersection of preperiodic varieties need not be
preperiodic.

Now let $X$ be as in (b). If $X$ is preperiodic then $\Hd_\varphi(X)=0$.
Otherwise $e_1(X)\ge\rho_B$ by Step 3, and~\eqref{eq:zhangineq} gives
$\Hd_\varphi(X)\ge\rho_B/(\dim X+1)\ge\rho_B/(n+1)$.
\end{proof}

\begin{remark}\label{rem:gap}
Part (a) shows that the projection hypothesis in (b) cannot be dropped, even
for fixed maps and positive height. The curves $X_j$ have growing fields of
definition, which geometric degree does not see. For $n=1$ the points $z_j$
give the same conclusion. In the normalization of Mavraki and
Yap~\cite[(2.7)]{MY} the height of $X$ is multiplied by $\dim X+1$, which
changes neither statement. For varieties projecting onto every factor, a
positive lower bound uniform in the maps follows from the height gap of Ji and
Yap~\cite[Proposition 8.4]{JY}, applied to a minimal dependent coordinate
projection. Their argument gives no value for the bound. Part (b) computes a
bound for fixed maps, including related maps, through the finite list of
Step 1 and the two terminating searches of Step 2.
\end{remark}
\section{Counting maximal special flats of sparse equations}\label{sec:sparsecount}

In this section $b=0$. The tests now have a bounded number of terms but
unbounded degree. Instead of the effective cut we use the sparse criterion,
Theorem~\ref{thm:sparse}.

\subsection{An incidence lemma}
Let $S\subset\AG^n$ be a special flat. In each free block choose one of
its coordinates as the free variable, giving $t_1,\ldots,t_v$. Let
$S^\circ\subset S$ be the open subset on which the $t_i$ are nonzero, lie
in distinct $G$-orbits, and lie outside the $G$-orbits of the nonzero
constant coordinates of $S$. Its complement lies in at most
\[
     h_n'=n+|G|\Big(\binom n2+n^2\Big)
\]
proper special hyperplanes of $S$. A \emph{sparse test on $S$ with at
most $r$ terms} is a complex linear combination $P$ of at most $r$
products of integral powers of the functions $x_i$ and $x_i-x_j$,
restricted to $S$. We require that no factor vanishes identically on
$S$ and that $P\ne0$ in $\C(S)$. Every factor is then nonzero on
$S^\circ$.

\begin{lemma}\label{lem:incidence}
Let $n\ge1$ and $r\ge2$. There are computable $\eta>0$ and $A_1\ge1$,
depending on $d,n,r$, with the following property. Let $S$ be a
special flat in $\AG^n$, let $P$ be a sparse test on $S$ with at most
$r$ terms, and let $\Sigma_0\ni0$ be $G$-stable and contained in
$\{\kk\le\eta\}$. Then the zeros of $P$ in $S^\circ$ with all
coordinates in $\Sigma_0$ lie on at most $A_1$ hyperplanes $t_i=e$ with
$e\in\Sigma_0$. The number $A_1$ does not depend on the coefficients, the
exponents or the constants of $S$.
\end{lemma}

\begin{proof}
Let $D_*$ be the maximum of $D(d,k,r')$ over $2\le k\le1+n+nr$ and
$2\le r'\le r!$. Let $\eta$ be at most $1/(2d)$ and at most the
corresponding allowances $\eps(d,k,r')$. If $\kk(c)\le1/(2d)$ then
$h(c)\le\log2+\tfrac12<\log4$ by~\eqref{eq:heightbound}. A parameter of
relative degree at most $D_*$ over $\Q(G)$ has absolute degree
$j\le D_*[\Q(G):\Q]$. The coefficients of its primitive minimal
polynomial are bounded by $2^je^{jh(c)}<8^j$. Let $\mathcal L$ be the
finite computable set of such parameters. Cover the zeros having some
free variable in $\mathcal L$ by at most $n|\mathcal L|$ hyperplanes.
Call the other zeros in question \emph{hits}.

Choose among the products a basis $P_1,\ldots,P_s$ of their span in
$\C(S)$, with $s\le r$. If $s=1$, then $P$ is a nonzero multiple of
$P_1$, which does not vanish on $S^\circ$. Let $s\ge2$, and suppose that
$w^{(1)},\ldots,w^{(s)}$ are hits whose sets of free $G$-orbits are
pairwise disjoint. Since $P$ is a nontrivial combination of the $P_j$
vanishing at all of them, $\det(P_j(w^{(k)}))=0$. Expand this
determinant in the original coordinates of the rows. List the constants
of $S$ once, identify equal entries, and adjoin $0$ to write powers of
$x_i$ as powers of differences. The result is a sum of at most $s!$
products of powers of differences of at most $1+n+ns$ distinct
parameters, with coefficients $\pm1$. All its factors are nonzero, and
all parameters satisfy $\kk\le\eta$.

Apply the sparse criterion over $K=\Q$, choosing each free
representative among the original coordinates of its block. Every free
orbit has relative degree greater than $D_*$, so it is replaced by an
independent variable. The free orbits of different rows are disjoint,
so the rows receive independent variables. Some constant orbits may
also be freed. Specialize those variables back to their values. This
keeps all factors nonzero, since the values preserve every distinctness
used in the products. We obtain $\det(P_j(T^{(k)}))=0$ for independent
generic points $T^{(1)},\ldots,T^{(s)}$ of $S$. But the $P_j$ are
linearly independent, so their evaluation vectors on $S^\circ$ span
$\C^s$ and the determinant is not identically zero. This contradiction
shows that a maximal set of hits with pairwise disjoint free orbits has
at most $s-1$ members. Every other hit has a free variable in the
$G$-orbit of one of their at most $n(s-1)$ entries. Hence
\[
      A_1=n|\mathcal L|+n^2(r-1)|G|
\]
hyperplanes suffice. If $S$ is a point there are no zeros.
\end{proof}

To locate the zeros we apply the criterion to a single zero. Let the
coefficients of $P$ and the constants of $S$ lie in a number field $K$
containing $G$. If every free variable of a zero had relative degree
greater than $D_*$ over $K$, the criterion would make $P$ vanish
identically on $S$. Hence every zero has a free variable in the finite
computable set of parameters of height less than $\log4$ and absolute
degree at most $[K:\Q]D_*$. This set may be larger than $A_1$.

\subsection{Proof of Theorem~\ref{thm:sparsecount}}
Let $\eta(d,n,r)$ and $A_1$ be as in Lemma~\ref{lem:incidence}. We build a
tree of special flats meeting $U_n$, starting with $\AG^n$. On a
special flat $S$ meeting $U_n$ no function $x_i$ or $x_i-x_j$ vanishes
identically. So every equation restricts to $S$ as a rational
function. If all equations vanish identically on $S$, the flat is
contained in the set of equations. We retain it and stop. Otherwise
choose an equation that does not vanish identically. It is a sparse
test on $S$ with at most $r$ terms.

We claim that every special flat $S'\subsetneq S$ contained in the set
of equations lies in one of at most $h_n'+A_1$ proper special hyperplanes
of $S$. Enlarge $\Sigma_0$ to $\Sigma_0\cup\pc$ for this step. It is
still $G$-stable and of small height, and it is infinite. Its points
are dense in $S'\cap U_n$, by the parametrization of $S'$ by its free
variables. These points are zeros of the chosen equation. Those in
$S^\circ$ lie on the hyperplanes of Lemma~\ref{lem:incidence}, and the
others lie on the $h_n'$ hyperplanes containing $S\setminus S^\circ$.
By irreducibility $S'$ lies in one of them. If it lies in $t_i=e$, then
$t_i$ is constant on $S'$, so $e\in\Sigma_0$ since $S'$ is special for
$\Sigma_0$. Discard the hyperplanes with $e\notin\Sigma_0$ and those not
meeting $U_n$. This proves the claim.

Recurse into each remaining hyperplane. The depth is at most $n$, so at
most $(1+h_n'+A_1)^n$ flats are retained. A maximal contained flat $S'$
lies in a retained flat $S$ with $S'\subseteq S$, by the claim. Since $S$
is contained, $S'=S$. This gives the bound
$N(d,n,r)=(1+h_n'+A_1)^n$, for any set of equations.

For a finite set of equations with algebraic coefficients the same tree
is computable. Whether an equation vanishes identically on a flat is
decidable. Replace the hyperplanes of Lemma~\ref{lem:incidence} by the
hyperplanes $t_i=e$ for all $i$ and all $e$ in the finite set located
above, with $e\in\Sigma_0$. This set also contains the free variable of
every zero in $\Sigma_0\cup\pc$. Finally keep the maximal retained
flats.

Let a single equation be given and let $Y$ be its zero set on $U_n$.
If the equation vanishes identically on $U_n$, then $Y=U_n$ has defect
zero and no proper optima. Otherwise
every component of $Y$ has codimension one, hence defect at most one.
Let $Z$ be optimal in $Y$ and strictly contained in a component. Then
$\delta(Z)=0$. So $Z$ is open in $\cl Z\cap U_n$, and being closed in
$U_n$ it equals $\cl Z\cap U_n$. Thus $\cl Z$ is contained in the
equation. If a strictly larger special flat were contained, it would
give a competitor of defect zero. Hence $\cl Z$ is maximal.
\qed

\subsection{Two equations}
The last assertion of Theorem~\ref{thm:sparsecount} fails for systems. The
following curve is defined by two equations with at most four terms
each.

\begin{example}\label{ex:twoeq}
Let $d=2$, so $G$ is trivial, and let $N\ge2$ be even. In $\AG^3$
consider the curve
\[
         y=x^N,\qquad z=x^{N+1}+x-2 .
\]
Its intersection with $U_3$ is irreducible. No coordinate is constant
and no two coordinates agree on it, so its defect is two. Let $x$ be a
root of $x^N=-1$. Then $y=-1$ and $z=-2$. The three entries are distinct
and nonzero, since $x$ is not real. Both $-1$ and $-2$ are PCF for
$z^2+c$. So the special closure of this point lies in the line
$y=-1,z=-2$, and its defect is at most one. The only larger irreducible
subset is the curve, of defect two. Hence all $N$ points are optimal.
Let $N$ be a power of two. Then every root is a primitive $2N$-th root
of unity and has the conjugate $e^{\pi i/N}$. This conjugate tends to
$1$, which escapes for $z^2+c$, so it escapes for large $N$. Since the
set of PCF parameters is Galois stable, no root is PCF for large $N$.
The $N$ points then have defect exactly one.
\end{example}

So the number of proper optima of positive defect of an irreducible
curve is not bounded by the number of variables and terms of a system
of two equations. Theorem~\ref{thm:sparsecount} still bounds the maximal
special flats of such a system. Theorem~\ref{thm:zp} bounds all
optima in terms of the degree, here $N+1$.

\section{Consequences and an example}\label{sec:consequences}

We prove the two corollaries of the introduction from Theorem~\ref{thm:zp} and
give a worked example with one parameter coordinate and two dynamical
coordinates.

\subsection{Plane curves}
\begin{proof}[Proof of Corollary~\ref{cor:dm}]
Take $a=2$, $b=0$ and the standard choice. The special flats of $\AG^2$ are the
whole plane, the lines $x=c$, $y=c$ with $c\in\pc$, the lines $y=\xi x$ with
$\xi\in G$, and the points of $\pc^2$. Let $Y\subset\C^2$ be a curve of degree at
most $B$ none of whose components is one of these lines. Each irreducible
component of $Y$ lies in no proper special flat, so its special closure is
$\AG^2$ and its defect is $2-1=1$. Let $p\in Y\cap\pc^2$. The point $\{p\}$ is a
special flat, so $\delta(\{p\})=0$. The irreducible closed subsets of $Y$
strictly containing $\{p\}$ are the components of $Y$ through $p$, and these
have defect $1>0$. Hence $\{p\}$ is optimal in $Y$. By part~1 of
Theorem~\ref{thm:zp} the sum of the degrees of the optima is at most $F(B)$.
Each point has degree one, so $\#(Y\cap\pc^2)\le F(B)$, and $M(d,B)=F(B)$ works.
Here $F$ is computed from $d$, $a=2$ and $b=0$ alone.
\end{proof}

DeMarco and Mavraki~\cite[Theorem 1.3]{DM} obtain a constant $M(2)$ for quadratic
PCF pairs by a compactness argument and give no formula for it. The corollary
gives a recursive function of the degree in every degree $d$ of the polynomial
family. It is also uniform over curves with complex coefficients.

\subsection{Preperiodic subvarieties of a product}
\begin{proof}[Proof of Corollary~\ref{cor:gn}]
Take $a=0$, $b=n$ and the standard choice. By Lemma~\ref{lem:prep} the proper
irreducible preperiodic subvarieties of $\AG^n$ are exactly the proper special
flats. Let $X$ be irreducible of dimension $m$ and degree at most $B$. If $X$ lies
in a proper special flat, then it lies in a proper irreducible preperiodic
subvariety. Otherwise part~3 of Theorem~\ref{thm:zp} applies. An irreducible
preperiodic subvariety $T$ of codimension at least $m+1$ is a special flat with
$\dim T+\dim X\le n-1<n$. So the union of the sets $X\cap T$ lies in a proper
Zariski closed subset of $X$ of degree at most $F_\varphi(B)=F(B)$.

For the last assertion, suppose $X\cap\mathrm{Prep}[m+1]$ is Zariski dense in $X$.
Its points lie in the union of the sets $X\cap T$ with $T$ of codimension $m+1$.
This union is contained in a proper closed subset unless $X$ lies in a proper
special flat. Hence $X$ lies in a proper irreducible preperiodic subvariety.
\end{proof}

Ghioca and Nguyen state their conjecture for disintegrated polynomials of a
common degree over $\Qbar$. Corollary~\ref{cor:gn} treats such polynomials
in the unrelated case, and it gives the bound in terms of the degree of $X$.
Theorem~\ref{thm:zp} itself does not need the degrees to agree. At the
finitely many places where some $g_k$ has bad reduction the canonical metric
is not the standard one. Lemma~\ref{lem:strictcut} absorbs this difference by
passing to finite iterates and to the ordinary height on the image of a
Segre--Veronese embedding. Unrelatedness is a hypothesis on the
input and is not decided by our method. It holds for pairwise multiplicatively
independent degrees, as in the example below. For a common degree it excludes
the diagonal and every other correspondence discussed in
Section~\ref{sec:scope}.

\subsection{An example with both kinds of coordinate}
\begin{example}\label{ex:worked}
Let $d=2$, so that $G$ is trivial, and take one parameter coordinate $x$ and two
dynamical coordinates $y_1,y_2$. Let
\[
   g_1(X)=X^2-X,\qquad g_2(X)=X^3+6 .
\]
They are nonexceptional. Indeed
$g_2$ has the critical point $0$ escaping to infinity, and $g_1$ is conjugate
to $w^2-3/4$, while a quadratic polynomial is exceptional only if it is
conjugate to $w^2$ or $w^2-2$. Their degrees $2$ and $3$ are
multiplicatively independent. The conjugation of $g_1$ is $u=z-1/2$, and the
filled Julia sets $K(g_k)$ are the sets of bounded
orbits. Let
\[
   Y=\{(t,\,t+4,\,-t-7):t\in\C\}\subset\AG^3 ,
\]
a line of degree one, with coordinates $(x,y_1,y_2)$. No coordinate is constant
on $Y$ and $Y$ lies in no proper special flat. So $\cl Y=\AG^3$ and
$\delta(Y)=2$.

\emph{The optima are $Y$ and exactly two points.} They are
\[
   p_0=(-2,\,2,\,-5),\qquad p_1=(-5,\,-1,\,-2).
\]
Three elementary bounds do the work. First $M_2\subset\{|c|\le2\}$, and
$M_2\cap\{|c|=2\}=\{-2\}$. Indeed let $|c|=2$ and $c\ne-2$. Then $|c+1|>1$, since
$|c+1|=1$ with $|c|=2$ forces $c=-2$. So $|P_2(c)|=|c||c+1|>2$ and the orbit
escapes, because $|z|>2\ge|c|$ gives $|z^2+c|\ge|z|^2-2>|z|$. In particular
$\Re c\ge-2$ on $M_2$ with equality only at $c=-2$. Second, put $u=z-1/2$. Then
$g_1(z)-1/2=u^2-3/4$, and $|u|>3/2$ implies $|u^2-3/4|\ge|u|^2-3/4>|u|$, so the
orbit escapes. If $|u|=3/2$ and the orbit is bounded, the same inequality is an
equality, so $u^2>0$ and $u=\pm3/2$. Hence $K(g_1)\subset\{|z-1/2|\le3/2\}$, which
gives $-1\le\Re z\le2$ on $K(g_1)$ with equality only at $z=2$ and $z=-1$. Third,
$|z|>2$ gives $|z^3+6|\ge|z|^3-6>|z|$, so $K(g_2)\subset\{|z|\le2\}$ and
$\Re z\ge-2$ on $K(g_2)$ with equality only at $z=-2$. Preperiodic points lie in
the filled Julia sets, and in the parameter case in $M_2$.

The special closure of a point $p\in Y$ is cut out by its special coordinates.
There are three possible pairs. For the pair $(x,y_1)$, $x\in\pc$ and
$y_1=x+4\in\Prep(g_1)$ give $\Re y_1\ge2$ and $\Re y_1\le2$. Equality holds in
both, so $x=-2$ and $y_1=2$. For the pair $(y_1,y_2)$, $y_2=-3-y_1$ with
$\Re y_2\ge-2$ gives $\Re y_1\le-1$, and $\Re y_1\ge-1$ on $K(g_1)$. So
$y_1=-1$ and $y_2=-2$. For the pair $(x,y_2)$ we have $|y_2|=|x+7|\ge5>2$ for
$|x|\le2$, so there is none. Now $-2\in\pc$, with orbit $0\mapsto-2\mapsto2\mapsto2$.
The points $2$ and $-1$ map to the fixed point $2$ of $g_1$, and $-2$ is fixed
by $g_2$. So $p_0$ and $p_1$ have two special coordinates each. Their third
coordinates $-5$ do not lie in $\pc$ or $\Prep(g_2)$, since $|-5|>2$ in both
cases. So $\delta(\{p_0\})=\delta(\{p_1\})=1$, and the only irreducible closed
subset of $Y$ strictly containing either is $Y$, of defect $2>1$. They are
optimal. A point of $Y$ with exactly one special coordinate has defect $2$, equal
to that of $Y$, so it is not optimal. A point with none has defect $3$. No point
of $Y$ has three special coordinates.

The sum of the degrees of the optima is $3$, so $F(1)\ge3$. These are the
optima that the algorithm of part 2 of Theorem~\ref{thm:zp} returns for the
input $Y$. The optimum $Y$ itself and both points have positive defect, so none
is a special point. The point $p_0$ has one parameter and one dynamical special
coordinate, and the point $p_1$ has two dynamical ones. The case of $p_0$ uses
the mixed rigidity of Theorem~\ref{thm:mixed}.
\end{example}

\section{Scope}\label{sec:scope}

\subsection{Related maps}
The unrelatedness hypothesis cannot simply be dropped from the definitions.
Take two copies of $g(X)=X^2+1$. The diagonal is invariant under $(g,g)$, and
the curve $y=-x$ maps onto it, since $g$ is even. Both are irreducible
preperiodic curves. Their affine intersection is the single point $(0,0)$. It
is not preperiodic, because the orbit of $0$ under $g$ escapes. So no smallest
preperiodic subvariety contains $(0,0)$, and the special closure is not defined.
Passing to $(\PP^1)^2$ adds the point at infinity to the intersection and does
not change this. Moreover the graphs $y=g^N(x)$ are invariant curves of degree
$2^N$.

Our proof fails at two places for related maps. Deleting a coordinate with the
equation $y=g^N(x)$ raises the degree without bound. And in the proof of
Proposition~\ref{prop:cover} an equation of kind (iii) can hold inside one row,
before any other row is chosen. Neither disjoint rows nor conjugation can avoid
an equation that the tuple itself satisfies. The example refutes neither the
dynamical Pink--Zilber conjecture of Ghioca and Nguyen~\cite[Conjecture
1.1]{GN}, which is stated in terms of codimension, nor a formulation with
another closure operation. For a fixed pair of nonspecial maps
Pakovich~\cite[Theorem 1.1]{Pakovich} shows that one iterate fixes all
dominating periodic curves. A bound on periods does not bound their degrees.
The deposits of Goel~\cite{GoelPakovich} bear on this case. We do not use them.

\subsection{Exceptional maps}
For exceptional maps the problem becomes one about algebraic groups. On
$\mathbb G_m$ the power maps act as endomorphisms, and the signed Chebyshev maps
are their images under $z\mapsto z+z^{-1}$. Preperiodic points correspond to
torsion points. The torus $\mathbb G_m^r$ and the split families of elliptic
curves times tori are mixed Shimura varieties. The December theorems
of~\cite{OpenAIZP,AAC,Sutherland} concern such varieties. They say nothing
about nonexceptional polynomials or the PCF locus, and a mixed list with one
nonexceptional factor does not reduce to them, because projecting away that
factor need not lower the dimension. On a parameter line the special points are
not torsion points of any group structure. For instance $-2$ is PCF for $z^2+c$
and is not a root of unity. We use none of these results in the proofs.

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5, Claude Haiku 5.5
and Claude Fable 5.2 from Anthropic in Claude Code. It also used GPT-6.2 Sol and GPT-6.3 Astra from OpenAI in Codex.

\clearpage
\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}